\documentclass[12pt,letterpaper]{article}
\usepackage[margin=1.22in,headheight=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array,longtable,tabularx,xcolor,microtype,fancyhdr}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172C46}
\definecolor{link}{HTML}{145D75}
\hypersetup{pdfauthor={David Ganz},colorlinks=true,linkcolor=ink,citecolor=link,urlcolor=link,bookmarksnumbered=true}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\allowdisplaybreaks[2]
\newcommand{\runningtitle}{Research manuscript}
\newcommand{\front}[2]{\hypersetup{pdftitle={#1}}\thispagestyle{plain}
\begin{center}\textcolor{link}{\rule{\linewidth}{1.1pt}}\par\vspace{1.1em}
{\LARGE\bfseries\color{ink}#1\par}\vspace{1.2em}
{\large David Ganz\par}\vspace{.5em}
{\small December 2026\par}
\end{center}
\begin{abstract}\noindent #2\end{abstract}
\par\vfill
\begin{quotation}\small
\noindent\textcolor{link}{\rule{\linewidth}{.5pt}}\par\medskip
\noindent\textbf{Keywords.} union-closed families, Frankl's conjecture, linear hypergraphs, maximal stable sets, incidence systems.\par\medskip
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 05D05. Secondary 05C65, 05C69.
\end{quotation}\clearpage
\tableofcontents\clearpage}
\renewcommand{\runningtitle}{Linear generators of point degree at most four}
\begin{document}
\front{Frankl's Conjecture for Linear Generators of Point Degree at Most Four}{Form all distinct unions, including the empty union, of a finite nonempty system of nonempty finite sets. We prove that if any two distinct generators meet in at most one point and each point belongs to at most four generators, some point occurs in at least half of these unions. The generator sizes may vary without bound. The same conclusion holds at point degree at most five for sizes $5$ through $14$, and at point degree at most six for sizes $6$ through $9$. In these three classes equality occurs only for all unions of blocks of a partition. We count failed vertex deletions in the transposed incidence system, using two deletion maps and a comparison of states obtained by adjoining edges. We also give an overlap criterion at degree three without linearity, estimates for large generators, and consequences for maximal stable sets in bipartite graphs without four-cycles.}
\section{The generator degree problem}\label{s:intro}

Let $\mathcal B=(B_i:i\in V)$ be a finite nonempty system of nonempty finite
sets. Its union closure is
\[
 \mathcal F=\biggl\{\bigcup_{i\in A}B_i:A\subseteq V\biggr\}.
\]
Write $X=\bigcup_{i\in V}B_i$. Each distinct member of $\mathcal F$ has
the same weight, even when it has many representations as a union. We call
a point $x\in X$ \emph{abundant} if
\[
 p_x=\frac{|\{F\in\mathcal F:x\in F\}|}{|\mathcal F|}\ \ge\ \frac12.
\]
The conjecture of Frankl asks for an abundant point in every finite
union-closed family with nonempty union. It suffices to treat families
containing the empty set, since adjoining it can only decrease the
frequencies. Such families are precisely the union closures above.

The two parameters that will matter are the sizes $b_i=|B_i|$ and the
degrees $k_x=|\{i\in V:x\in B_i\}|$. Say that $\mathcal B$ is
\emph{linear} when $|B_i\cap B_j|\le1$ for distinct indices. Under this
condition we prove the following result.

\begin{theorem}\label{t:main}
If $\mathcal B$ is linear and $k_x\le4$ for every $x\in X$, then
$\mathcal F$ has an abundant point.
\end{theorem}

There is no bound on the number of sets, no uniformity assumption and
no restriction on the number of points private to one generator.
In particular triples may coexist with arbitrarily large generators.
The treatment of this coexistence is an important part of the proof.
One cannot simply discard the triples. A conclusion about frequencies in
the smaller closure would refer to a different counting measure.

We also give a result for degree five. The interval in this statement
is a range for which one system of inequalities works simultaneously.

\begin{theorem}\label{t:five}
Suppose that $\mathcal B$ is linear, that $k_x\le5$ for every $x\in X$,
and that $5\le b_i\le14$ for every $i\in V$. Then $\mathcal F$ has
an abundant point.
\end{theorem}

A separate argument applies at arbitrary bounded degree when sufficiently
many of the other incidences at each generator have small degree.
It gives an explicit test on the degree list, including a bound in
terms of the minimum generator size alone. Thus the upper endpoint in
Theorem~\ref{t:five} is local to that proof. With a variable charge
for a pair of witnessing edges, we go one degree further in
Theorem~\ref{t:six}. For linear generators of sizes six through
nine, point degree at most six suffices. In all three linear
results we prove in Theorem~\ref{t:strictfull} that equality occurs
only for the union closure of a partition.

There is a related result without linearity. Identify points which
belong to precisely the same generators, retaining one representative
of each class. Use the sizes and intersections \emph{after} this
identification in the next statement.

\begin{theorem}\label{t:three}
Suppose that $k_x\le3$ for every point. If a reduced generator has size
one or two there is an abundant point. Otherwise a sufficient condition
for abundance is that for each ordered pair $(t,s)$ of distinct
indices with $c=|B_t\cap B_s|\ge2$ one has
\begin{equation}\label{eq:overlap}
 \frac{2(b_t-c)}{b_t-1}\ \ge\ \frac{b_s}{b_s-1}.
\end{equation}
In particular, for constant reduced size $b\ge3$ it suffices that every
intersection have size at most $\lfloor b/2\rfloor$.
\end{theorem}

We give a weighted version in Section~\ref{s:three}. The argument
illustrates exactly where allowing more than one common point changes
the proof. It is shorter than the linear degree-four argument, so a
reader interested only in degree three can go directly from the state
count in Section~\ref{s:states} to that section.

\subsection{Which degree is bounded?}

A point of degree four may occur in almost every member of the union
closure. Its degree counts the generators containing it, before taking
unions. For example, in a collection of generators each having its own
private point, the representations are unique. A point of degree $k$
is then present with probability $1-2^{-k}$. At the other extreme, if
one generator is the union of many others there may be a large class of
representations giving a single set. Counting representations would
give $1-2^{-k}$ for every system, a quantity of little use here.

Every family containing the empty set admits a canonical choice of
nonempty generators, the members which are not unions of proper
submembers. Indeed, induction on size expresses every member as a union
of those members. Conversely every generating list must contain each
such member. Consequently one may delete redundant generators before
applying Theorem~\ref{t:main}. Deletion cannot increase a degree or an
intersection between surviving sets. In the degree-five theorem deletion
also preserves the bounds on the sizes of the surviving sets. Reduction
by identifying points is a different operation, which can decrease
sizes. The order of these operations matters when applying a numerical
size test.

Linearity has two equivalent interpretations. In the incidence graph it
means that there is no cycle of length four. On transposing the incidence
matrix, the sets now indexed by points also meet in at most one vertex.
It is the latter form that allows us to control the effects of deleting
one vertex from a union.

\subsection{An outline of the count}

On transposing the system, the sets indexed by points have size at most
four in the main theorem. Call them edges. A union of edges is a
\emph{state}. A row of the original family corresponds to a state in
which exactly the edges of its missing points are contained. This is a
bijection, with no change in the counting measure.

For a vertex of a state there are two questions. Can the vertex be
deleted leaving a state? How many of its incident edges are missing?
The first question gives an upper bound for the frequency of the
vertex. The second measures how much smaller the frequencies of its
incident edges are than its own frequency. The aim is to show that the
loss caused by failed deletions can be paid out of these differences.

In the linear case a deletion fails precisely when it deprives a
different vertex of its sole contained edge. Such a vertex is a leaf.
A leaf therefore produces both a cost, by preventing deletions, and a
supply, because nearly all of its incident edges are missing. At degree
two, in the terminology of point degrees, this much information already
gives a useful averaging result. At degree four one leaf can obstruct
three deletions. A local accounting restricted to that state would
often ask too much of the leaf.

We use three ways of comparing states. The first removes all the
leaves of a specified edge. Among the surviving vertices of this edge,
the number of other incident edges containing leaves is exactly
preserved. In particular an account which has to pay for this move
knows how many witnesses the source account had. This permits
substantially different charges in the cases of one and two witnesses.
The second move removes a vertex and its dependent leaves. A prescribed
cyclic order sends charges to different vertices on the other edges.
Conditioning on there being just one witnessing edge gives a linear
bound for the number of inverse choices. Finally one can go up from a
leaf by adjoining several incident edges. The structure of the resulting
images allows one to sum contributions from several degrees while
controlling repetitions.

The first two moves suffice for Theorem~\ref{t:five}. For
Theorem~\ref{t:main}, large generators are treated by the third move.
Small generators with very few neighbours of comparable size require
an additional use of the same move, now on a prescribed subset of
their incident edges. We give the parameter choices and the
verification separately. This distinguishes the combinatorial
multiplicities, which apply more generally, from the particular
numerical bounds.

\section{Precedents and differences in scope}\label{s:prior}

\subsection{Generators and bipartite graphs}

The dual formulation in terms of a generator contained in at most
half the unions is classical. Knill \cite{Knill} proves the case of
a graph on the dual side. In the notation of this paper this gives
abundance when every point is in at most two generators. As recorded in \cite{BCST}, Llano and coauthors \cite{Llano}
also proved this degree-two result. Knill's proof
studies local incidences at a particular edge. The average we derive
in Section~\ref{s:graph} samples a vertex first and an edge second.
We use the degree-two case to explain the deletion inequality and make
no priority claim for the existence of an abundant point in that case.

Bruhn, Charbit, Schaudt and Telle \cite{BCST} develop a formulation
using maximal stable sets. In a bipartite graph with no isolated vertices
one asks for a vertex in each part belonging to at most half the maximal
stable sets. Their paper proves the graph conjecture for several
classes, including subcubic bipartite graphs. The two parts here play
different roles. In the incidence graph of Theorem~\ref{t:main}, one
part has maximum degree four and the other may have unbounded maximum
degree. We obtain the rare vertex on the bounded side. To obtain a
conclusion for the other side by the same theorem requires checking
the hypotheses in that direction too. We give the correspondence and
the resulting statements in Section~\ref{s:applications}.

Bruhn and Schaudt \cite{BS} survey the relations among the family,
lattice and graph problems. For the question of a lower bound valid for
all systems, the entropy approach introduced by Gilmer \cite{Gilmer}
addresses the absence of structural hypotheses. Our counts use the
hypotheses on the incidence matrix at several points and do not give
a half bound for an arbitrary matrix.

\subsection{Extensions of a prescribed configuration}

A system $\mathcal B$ is called Frankl-complete if every union-closed
family containing $\mathcal B$ has an abundant point in $X$. The family
may use points outside $X$. Frankl-completeness implies abundance in
the generated family. The converse need not hold. Poonen's weighting
criterion \cite{Poonen} studies a common choice of point weights against
all admissible extensions. Work of Morris \cite{Morris} and of
Pulaj and Wood \cite{PW} investigates configurations sufficient for
such a conclusion. The result of Vaughan \cite{Vaughan} about three
triples meeting at a point is particularly relevant because it rules
out one costly arrangement of small generators in our proof.

Two recent preprints on Hexagon bear directly on this distinction.
Long \cite{LongLinear} gives a local criterion for Frankl-completeness
of linear systems. In particular, for a linear $b$-uniform system an
average point degree of at least
\[
 \frac{2^{b-1}-1}{b-1}
\]
suffices, and for regular systems this is also necessary. Liu
\cite{Liu} treats the number of uniform sets forcing
Frankl-completeness, including the asymptotic order for fixed
uniformity. For our application the ambient family must be exactly
the generated family. There are systems of degree four covered here
which fail the extension criterion by an arbitrarily large factor.
Section~\ref{s:examples} gives an explicit connected class and a
direct obstruction to Frankl-completeness.

The proof of the special case of Vaughan's theorem needed here is
included below. It uses the unpaired omissions and the order on a row
from Long's sufficiency argument. The order organizes assignments
within an arbitrary extension. The later state argument instead uses
a bijection depending on the generators being exhaustive. It does not
extend to arbitrary rows which have been added to the closure.

\subsection{Two ambient cubes}

Write $M=|\mathcal F|$, $n=|X|$ and $v=|V|$. Density restrictions
on the original cube concern $M/2^n$. For example the recent
preprint \cite{LongDensity} studies a lower bound on this quantity.
Our application in Section~\ref{s:applications} concerns $M/2^v$.
The dimensions can differ by an arbitrarily large factor. Replacing
the ground set by the set of generators transposes the incidence
matrix and interchanges presence of a point with failure of containment
of an edge. Applying an abundance theorem to the transposed family
without accounting for this change of event would give the wrong
inequality.

In the results below all counts, including the configuration lemma,
are proved directly. The literature comparisons identify antecedents
and overlapping classes. They do not assume the validity of a claimed
solution to the unrestricted conjecture.

\section{A local configuration of triples}\label{s:triples}

We record two elementary reductions and prove the local fact used for
the degree-four theorem. The argument in this section takes place in
the original family. Rows are its distinct members.

The first observation is due to Sarvate and Renaud \cite{SR},
as recorded in \cite[Section 5]{BS}.

\begin{lemma}\label{l:small}
A union-closed family containing a singleton or a two-element member has
an abundant point in that member.
\end{lemma}
\begin{proof}
For a singleton, adjoining it injects the rows omitting its point into
rows containing it. For $\{x,y\}$, adjoining the pair injects the rows
containing neither into the rows containing both. If $N_j$ counts the
rows meeting the pair in exactly $j$ points, we get $N_2\ge N_0$.
The sum of the two frequencies is therefore
$(N_1+2N_2)/(N_0+N_1+N_2)\ge1$.
\end{proof}

The following is the linear case of the theorem of Vaughan. We include
the weights, since they make clear why three triples suffice.

\begin{lemma}[Vaughan, linear case]\label{l:triple}
Let a finite union-closed family contain the triples
$\{z,a_i,b_i\}$ for $1\le i\le3$, with all seven indicated points
distinct. Write $S$ for their union. Put $w_z=2$ and $w_j=1$ for the
other points of $S$. Then
\[
 \sum_{j\in S} w_j p_j\ \ge\ 4.
\]
\end{lemma}

\begin{proof}
We specialize the assignment argument of \cite[Theorem 1]{LongLinear}.
For each $j\in S$, pair a row omitting $j$ with the row obtained by
adjoining $j$ whenever that row exists. Pairings are separate for
different $j$. An unpaired omission of $j$ needs weight $w_j$ and
an unpaired occurrence of $j$ has weight $w_j$ available. It suffices
to assign the former to the latter within their capacities.

For an incidence of $j$ with a prescribed triple $e$ put
\[
 A_{j,e}=\begin{cases}2/3& j=z,\\ 1& j\ne z.\end{cases}
\]
These numbers sum to $w_j$ over the prescribed triples containing $j$.
For every nonempty $T\subseteq e\setminus\{j\}$ they satisfy
\begin{equation}\label{eq:petal}
 (2^{|T|}-1)A_{j,e}\le w(T),\qquad w(T)=\sum_{i\in T}w_i .
\end{equation}
For a singleton $T$ this follows from the minimum weight one.
For the entire pair it is equality, with right side two or three.

Given an unpaired omission in $R$ of a point $j$, for each such $e$
choose an inclusion-minimal row $Y$ with
$R\cup\{j\}\subseteq Y\subseteq R\cup e$. Union closure provides the
upper endpoint. Assign $A_{j,e}$ to $Y$. The difference $P=Y\setminus R$
contains $j$, lies in $e$, and has size at least two because the
omission was unpaired.

Fix $Y$ and order its points by $i\preceq k$ if every row contained
in $Y$ that contains $i$ also contains $k$. This is a preorder.
We use the partial order on the classes of points implying one another.
The set $P$ is closed downwards, as is seen by testing the row $R$.
Also $j\preceq k$ for every $k\in P$. Otherwise a row witnessing
failure of that implication, united with $R$, would contradict
minimality of $Y$. Thus the class $C$ of $j$ is the least class in
$P$ and a minimal class in the entire order. For such a class let
$R_C$ consist of those points of $Y\cap S$ with $C$ as the unique
minimal class below them. We have
\[
 C\subseteq P\subseteq R_C\cap e.
\]
Indeed every class below a point of $P$ lies in $P$. The sets $R_C$
for different minimal classes are disjoint.

If $C=\{j\}$, all points of $R_C$ other than $j$ are unpaired
occurrences. Removing such a point would leave $j$ without a point
it implies. For fixed $e$ the possible differences $P$ are determined
by a nonempty subset of $T=(R_C\cap e)\setminus\{j\}$. Each difference
determines its source row. Inequality~\eqref{eq:petal} therefore bounds
the total assigned from $e$ by $w(T)$, with zero assigned for empty
$T$. The triples through $j$ meet only at $j$, so these available
weights are disjoint.

If $|C|\ge2$, every point of $R_C$ is an unpaired occurrence, by
retaining a different point of $C$ when testing removal. There is at
most one prescribed triple containing $C$. Put $H=R_C\cap e$ for
this triple. Each $j\in C$ has at most $2^{|H|-|C|}$ choices of $P$.
If $|H|=|C|$, capacity suffices since $A_{j,e}\le w_j$.
The only remaining case has $|C|=2$ and $|H|=3$. The total is at
most $2\cdot2\cdot1=4=w(H)$. This proves the capacity bound for
each $Y$. Summing the differences of the weights of unpaired
occurrences and omissions gives the claimed inequality.
\end{proof}

This proof applies without a restriction on the sizes of other rows.
For the rest of the main theorem we may accordingly suppose that
each point belongs to at most two generators of size three. We will
use this consequence only when a contained edge has two leaves and
one or two other vertices.

\section{The state space and the deletion identity}\label{s:states}

\subsection{A bijection for distinct unions}

Regard $V$ as a vertex set, and make one edge for each point by putting
\[
 E_x=\{i\in V:x\in B_i\}.
\]
We keep labels $x$ even if two edges agree, except where identification
is explicitly stipulated. Thus the number of incidences of vertex $i$
is $b_i$. A point occurring only in $B_i$ gives a singleton edge
$\{i\}$. Call $i$ a \emph{private vertex} if it has at least one
such edge. The term refers to the presence of a private point in its
generator.

A state is a set $U\subseteq V$ which is a union of edges, with the
empty union allowed. Write $\mathcal U$ for the set of states.
An edge is \emph{live} at $U$ when $E_x\subseteq U$, and missing
otherwise. Define
\[
 L(U)=\{x:E_x\subseteq U\},\qquad
 d_i(U)=|B_i\cap L(U)|.
\]
A subset of $V$ is a state precisely when every one of its vertices
has a live incidence. This criterion includes the empty set.

\begin{lemma}\label{l:bijection}
The maps
\[
 U\longmapsto F(U)=\bigcup_{i\notin U} B_i,\qquad
 F\longmapsto U(F)=\bigcup_{x\notin F}E_x
\]
are inverse bijections between $\mathcal U$ and $\mathcal F$.
In particular $X\setminus F(U)=L(U)$.
\end{lemma}
\begin{proof}
For any $U\subseteq V$, the condition $x\notin F(U)$ means precisely
that all generators containing $x$ have their indices in $U$.
For a state the union of these live edges recovers $U$. Conversely if
$F=\bigcup_{i\in A}B_i$, every edge of a point outside $F$ avoids
$A$. Thus $A\subseteq V\setminus U(F)$ and $F\subseteq F(U(F))$.
Each index outside $U(F)$ has its generator contained in $F$, giving
the reverse inclusion.
\end{proof}

Give states the uniform probability law, and use $\mathbb P$ and
$\mathbb E$ for this law. For every point we have
\begin{equation}\label{eq:absence}
 1-p_x=\mathbb P(E_x\subseteq U).
\end{equation}
The required direction is an \emph{upper} bound on the probability of
containment. In particular, a lower bound on an average live degree
does not by itself help.

\subsection{The term for a failed deletion}

A vertex $i\in U$ is \emph{blocked} when $U\setminus\{i\}$ is not a
state. Write $C_i$ for the event that $i$ is blocked. A \emph{witness}
for this event is a vertex $t\in U\setminus\{i\}$ such that every live
edge through $t$ contains $i$. A blocked vertex has at least one
witness, since one of the remaining vertices must lose all its live
incidences. The converse holds for the same reason.

There is also a failure event in the other direction. Let $Z_i$ denote
the event that $i\notin U$ and $U\cup\{i\}$ is not a state. For each
$i$ the deletable states containing it are paired bijectively with
the states omitting it in which it can be added. Consequently
\begin{equation}\label{eq:identity}
 2\mathbb P(i\in U)
  =1+\mathbb P(C_i)-\mathbb P(Z_i).
\end{equation}
In particular a vertex with no usable witnesses has presence
probability at most $1/2$. The event $Z_i$ is worth keeping even if
one only seeks a non-strict conclusion. For a nonprivate vertex it
contains the empty state.

\begin{definition}\label{d:account}
Give each incidence $(i,x)$, $x\in B_i$, a weight $q_{ix}\ge0$.
Put
\[
 w_i=\sum_{x\in B_i}q_{ix},\qquad
 W_x=\sum_{i\in E_x}q_{ix},\qquad W=\sum_i w_i=\sum_x W_x .
\]
At the pair $(U,i)$ define the supply and the demand by
\[
 S_i(U)=\mathbf 1_{\{i\in U\}}\sum_{x\in B_i\setminus L(U)} q_{ix},
 \qquad
 D_i(U)=\frac{w_i}{2}\mathbf 1_{C_i}.
\]
An account means a pair $(U,i)$ with $i\in U$. Supplies and demands
are zero at all other pairs.
\end{definition}

\begin{proposition}\label{p:account}
For any incidence weights one has
\begin{equation}\label{eq:master}
 \sum_x W_x(p_x-1/2)=
 \sum_i\mathbb E\bigl[S_i-D_i\bigr]
 +\frac12\sum_i w_i\mathbb P(Z_i).
\end{equation}
If the total supply over all accounts covers the total demand and
$W>0$, some point is abundant. If also a nonprivate vertex has positive
weight, then
\begin{equation}\label{eq:strict}
 \max_x p_x\ \ge\ \frac12+
 \frac{\sum_{i\ {\rm nonprivate}} w_i}{2MW}.
\end{equation}
\end{proposition}
\begin{proof}
The live incidence weight at $i$ is
$w_i\mathbf 1_{\{i\in U\}}-S_i(U)$. Its expectation also equals
$\sum_{x\in B_i}q_{ix}(1-p_x)$. Sum over $i$ and use
\eqref{eq:identity}. For the last assertion use the empty state in
each of the indicated events and divide by $W$.
\end{proof}

This is an equality of sums of weights, so its application permits
transfers between accounts. A convenient verification procedure is to
decide what each account pays, bound the sum of all its payments by
its supply, and show that every demand receives at least the required
amount. In a group of accounts we may first sum their available
weights and then allocate this sum. In that case we must check that
none of the same supplies is used again. All families in this paper
are finite. Thus these statements may equivalently be expressed by
ordinary finite double counting, with no measure-theoretic qualification.

\subsection{Leaves and private vertices}

A vertex of live degree one is a \emph{leaf}. In a linear system
two different edges containing two common vertices would give two
generators containing two common points. This remains true with
labels even if there are repeated singleton edges. It follows that
a witness is a leaf, since all of its live edges contain two specified
vertices. Conversely a leaf witnesses the obstruction at each other
vertex on its edge.

For a nonleaf $i\in U$, denote by $m_i$ the number of live edges at
$i$ containing at least one leaf. Then $C_i$ holds if and only if
$m_i>0$. A leaf is blocked precisely when its edge has a second leaf.
It is important here to count edges, since two leaves on the same
edge obstruct the same deletion of a given nonleaf.

A private vertex need not be deletable. For example, if the edge
$\{i,j\}$ is live and is the only live edge at $j$, then $i$ is
blocked even if it has a singleton edge. What holds is that a private
vertex can be a leaf only on a singleton edge. Such a leaf can never
witness a failed deletion, and cannot itself be blocked. We shall use
the two facts separately.

\section{Averaging at degree two}\label{s:graph}

The first application of \eqref{eq:master} does not move any weight
between states. It explains why a factor of two appears in the more
involved estimates below.

\begin{proposition}\label{p:graph}
Suppose all point degrees are at most two, all point incidence sets
are distinct, and every generator has size at least two. Then
\begin{equation}\label{eq:graph}
 \frac1{|V|}\sum_{i\in V}\frac1{b_i}\sum_{x\in B_i}p_x
 \ \ge\ \frac12+
 \frac{|\{i:i\text{ is nonprivate}\}|}{2M|V|}.
\end{equation}
\end{proposition}
\begin{proof}
Distinctness of the edges and the degree bound imply linearity.
Give vertex $i$ unit weight divided uniformly among its incidences.
A leaf supplies $1-1/b_i\ge1/2$. It can witness at most one blocked
vertex, since its sole live edge has at most two endpoints. For each
blocked vertex choose a witness and use $1/2$ from that witness.
Distinct blocked vertices use different leaves. When a pair of leaves
witnesses each other, each uses the other's supply, which is permitted.
This proves the supply inequality separately in every state. The last
term in \eqref{eq:master} gives the stated improvement.
\end{proof}

Identifying two points with identical incidence sets preserves the
number of rows and every retained frequency. Indeed either both points
are present in a row or neither is present, so the deleted column can
be recovered from the retained column. Repeating this leaves distinct
incidence sets, and nonempty generators remain nonempty. Applying
Lemma~\ref{l:small} or Proposition~\ref{p:graph} recovers the
existence conclusion of Knill \cite{Knill} for arbitrary systems of
point degree at most two.

In dual graph terminology, a state is a set of vertices inducing no
isolated vertex without a loop. The sampled edge in
\eqref{eq:graph} is obtained by choosing a uniformly random vertex
and then a uniformly random incident edge, counting a loop once.
This is generally different from choosing a uniformly random edge.
For example, in a graph of two distinct vertex degrees the probability
of a given non-loop edge with endpoints $i,j$ is
$(1/b_i+1/b_j)/|V|$. The expression is forced by the choice of unit
vertex weights. The flexibility to vary this sampling law will be
useful in higher degrees.

\section{Degree three with intersections}\label{s:three}

Throughout this section distinct points have distinct incidence sets,
$b_i\ge3$, and $k_x\le3$. No linearity is assumed. A witness for a
failed deletion may now have several live incidences. The small size
of the edges limits the number of deletions for which such a witness
can be responsible.

\subsection{A weighted overlap test}

\begin{theorem}\label{t:thirdweighted}
Let $1<w_i\le3/2$, $\delta_i=w_i-1$, and assume
$q_{ix}\ge\delta_i/2$ on all incidences. Suppose further that $q_{ix}\ge\delta_i$ whenever $E_x$ meets another edge in two or more vertices. Assume
\begin{align}
 w_i-q_{ix}&\ge 1 &&\text{if } |E_x|=3,\label{eq:threeleaf}\\
 w_i-q_{ix}&\ge 3/4 &&\text{if } |E_x|=2.\label{eq:twoleaf}
\end{align}
For each ordered pair $t\ne s$ with $|B_t\cap B_s|\ge2$ assume
\begin{align}
 \sum_{x\in B_t\setminus B_s}q_{tx}&\ge w_s/2,\label{eq:thirdout}\\
 |B_t\setminus B_s|&\ge2.\label{eq:thirdsize}
\end{align}
Then $\sum_i\mathbb E[S_i-D_i]\ge0$ and
Proposition~\ref{p:account} applies.
\end{theorem}

The lower bound on incidences will pay for a possible correction
to the charge for a single leaf. The larger lower bound applies only
where two corrections can meet.

\begin{proof}
First use only the supplies at leaves. A singleton needs no payment.
On a live edge with just one leaf pay $1/2$ to every nonleaf on that
edge. With three endpoints the supply is at least one, and with two
it is at least $3/4$. With at least two leaves pay those leaves
their full demands and each nonleaf $1/2$. On a triple with two
leaves this uses at most $2(3/4)+1/2=2$. On a pair of leaves it
uses at most $3/2$. Three leaves on a triple also have enough.

A blocked leaf must have a leaf witness even without linearity.
Indeed every live edge of a witness must contain the blocked leaf
and so must be that leaf's unique edge. Thus the preceding step
settles all blocked leaves. A blocked nonleaf with a leaf witness
now requires at most $\delta_i/2$ more.

For each blocked vertex $s$ with no leaf witness choose a witness
$t$. It is a nonleaf. It cannot witness two distinct other vertices,
since two distinct live edges through $t$ would then both have to be
the same triple. Hence the chosen witnesses are distinct. All live
edges through $t$ contain $s$, so at least two points lie in
$B_t\cap B_s$ and every incidence in $B_t\setminus B_s$ is missing.
By \eqref{eq:thirdout} the supply pays for $s$, and
\eqref{eq:thirdsize} gives $d_t\le b_t-2$. Moreover such a paying
witness cannot itself have a leaf witness. A leaf on an edge through
$t$ would lie on an edge containing $s$, and would witness $s$
as well. Here $s$ is a nonleaf by the preceding paragraph.

There remain the residual demands at nonleaves with leaf witnesses.
If $d_i\le b_i-2$, two missing incidences have total weight at least
$\delta_i$, sufficient for the residual. If $d_i=b_i$ choose one
witnessing edge and delete all its leaves. Only this live edge is
lost, and its nonleaves all keep at least one live incidence. At
$i$ the resulting live degree is $b_i-1\ge2$. Its sole missing
incidence identifies the deleted edge, and adjoining the edge
recovers the source uniquely. This requests at most $\delta_i/2$
from the resulting account, which cannot have been used as a paying
nonleaf witness.

It remains to pay at live degree $b_i-1$. In the case of a request
from the preceding paragraph the sole missing incidence must cover
both that request and any residual of its own. If the missing
incidence has weight at least $\delta_i$, the sum is available.

If its weight is smaller, the deleted edge meets every other edge
through $i$ only at $i$. The source needed a positive correction
only if there was exactly one edge at $i$ containing leaves, since
two such edges pay one in total. When the leaves are deleted, no
other vertex on any other live edge through $i$ changes degree.
Consequently the receiving account has no leaf witness of its own.
In this case $\delta_i/2$ suffices. The same lower bound suffices
when there is no incoming request. All demands are now covered.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:three}]
The reduction by identical incidence sets was justified after
Proposition~\ref{p:graph}. If necessary apply Lemma~\ref{l:small}.
Otherwise take
\[
 q_{ix}=\delta_i=\frac1{b_i-1},\qquad
 w_i=\frac{b_i}{b_i-1}.
\]
The leaf supplies are one on all nonsingleton edges.
Condition~\eqref{eq:overlap} is exactly \eqref{eq:thirdout}.
It implies \eqref{eq:thirdsize} since one missing incidence has
weight at most $1/2<w_s/2$. The weighted theorem proves the
assertion. For equal sizes the inequality becomes $2(b-c)\ge b$.
\end{proof}

\subsection{An asymmetric example}

Consider a reduced degree-three system in which every two generators
have intersection at most one except $B_t,B_s$, which meet in three
points. Suppose $b_t=b_s=5$ and the two points of each outside the
intersection have degree at most two. The uniform test fails for
this pair since $2(5-3)<5$. Give $t,s$ weight $6/5$ each. On
each of their shared points put $1/5$, and on each outside point
put $3/10$, separately in each generator. Then the outside weight
at either vertex is $3/5$, exactly the half-weight of the other
vertex. On a triple edge through one of the two vertices the
incidence is necessarily shared, so a leaf there supplies one.
On a pair edge the supply is at least $9/10$. All other vertices
can use the uniform weights if their sizes are at least three.
This proves abundance by Theorem~\ref{t:thirdweighted}.

Such systems can be formed by giving each shared point its own
third generator and using different generators for the outside
points. The remaining generators can be completed to large sizes
by taking their indices as vertices of a simple graph of minimum
degree at least three and adding a new point for each edge of that
graph. No additional repeated intersection is created. This shows
why keeping incidence weights separate from vertex weights can
improve an overlap condition even with equal sizes at the two
vertices in question.

\subsection{An obstruction to a direct extension}

The bound of one payment per nonleaf witness used a property of
triples. With four vertices in an edge, the distinct edges
$\{t,s,r,u\}$ and $\{t,s,r,v\}$ may be all the live edges at $t$.
Then $t$ witnesses both $s$ and $r$. In general put
\[
 H_t(U)=\bigcap_{\substack{x\in B_t\\E_x\subseteq U}}E_x
                 \ \setminus\{t\}\qquad(t\in U),
\]
where the set difference is taken after the intersection. This set is
precisely the set of vertices witnessed by $t$. One useful general
test follows by summing over these sets with repetitions.

\begin{proposition}\label{p:general}
For arbitrary finite systems, if $W>0$ and
\[
 \sum_{U\in\mathcal U}\sum_{t\in U}
 \left(S_t(U)-\frac12\sum_{s\in H_t(U)}w_s\right)\ge0,
\]
then $\mathcal F$ has an abundant point.
\end{proposition}
\begin{proof}
Every blocked vertex belongs to at least one of the sets $H_t(U)$.
Apply Proposition~\ref{p:account}.
\end{proof}

This test is intentionally sufficient. When a single edge carries
several leaves, counting all their witnesses separately can be
wasteful. The linear proofs will pay the demand of a blocked leaf
once, regardless of how many other leaves are on its edge.

\section{Adjoining edges at one vertex}\label{s:adjoin}

From here through the proofs of Theorems~\ref{t:main} and
\ref{t:five} we assume linearity. This section compares states by
adding edges. It provides a general criterion as well as the estimates
needed for large vertices in the main theorem.

\subsection{A comparison with prescribed live incidences}

Fix a nonprivate vertex $i$. For nonempty $A\subseteq B_i$ write
\[
 N_i(A)=|\{U\in\mathcal U:L(U)\cap B_i=A\}|,\qquad
 c_y=\frac1{2^{k_y-1}-1}\quad(y\in B_i).
\]
All denominators are nonzero. If $i$ is private, its leaves need
no payments, so no such estimate will be needed.

\begin{lemma}\label{l:add}
For disjoint subsets $A,T\subseteq B_i$ with $A\ne\varnothing$,
\begin{equation}\label{eq:add}
 N_i(A\cup T)\ \ge\ N_i(A)\prod_{y\in T}c_y .
\end{equation}
\end{lemma}
\begin{proof}
Adjoin to a state counted by $N_i(A)$ the union of the edges
$E_y$ for $y\in T$. The result is a state. The sets
$E_x\setminus\{i\}$ for $x\in B_i$ are pairwise disjoint.
Hence the new live incidences at $i$ are exactly those in $T$.
In recovering the old state one needs only the old traces on
$E_y\setminus\{i\}$ for $y\in T$. Each such trace was a proper
subset, yielding at most $2^{k_y-1}-1$ choices. Multiplying gives
the claimed multiplicity bound.
\end{proof}

For the applications it is useful to keep a distinguished live
incidence. If $A=\{x\}$ and $T$ is selected only among a prescribed
set of incidences not containing $x$, the live list in the image
can sometimes identify $x$. Then there is no need to divide by the
number of ways to choose it. We will use this observation for the
two smallest positive values of an auxiliary degree in
Section~\ref{s:pool}.

\subsection{A degree-list criterion}

Choose $w_i\ge0$, and distribute it uniformly over the incidences
at each vertex. For a nonprivate vertex put
\begin{equation}\label{eq:kernel}
 K_i(x)=
 \sum_{T\subseteq B_i\setminus\{x\}}
 \left(\frac1{|T|+1}-\frac1{b_i}\right)\prod_{y\in T}c_y .
\end{equation}

\begin{proposition}\label{p:kernel}
With these weights,
\[
 \sum_{U\in\mathcal U} S_i(U)\ \ge\
 w_i \sum_{x\in B_i} N_i(\{x\})K_i(x)
\]
for each nonprivate vertex. Consequently if $W>0$ and
\begin{equation}\label{eq:criterion}
 w_i K_i(x)\ \ge\ \frac12\sum_{j\in E_x\setminus\{i\}} w_j
\end{equation}
for every such $i$ and every $x\in B_i$, then $\mathcal F$ has
an abundant point.
\end{proposition}
\begin{proof}
Write the supply sum as
$\sum_{A\ne\varnothing}w_i(1-|A|/b_i)N_i(A)$.
For each $x\in A$, Lemma~\ref{l:add} gives a lower bound for $N_i(A)$
from the singleton $\{x\}$. Average the bounds over $x\in A$. On
putting $T=A\setminus\{x\}$ the coefficient becomes
\[
 \frac{1-|A|/b_i}{|A|}=\frac1{|T|+1}-\frac1{b_i}.
\]
This proves the supply estimate. All witnesses in a linear system are
leaves on nonsingleton edges, which must be at nonprivate vertices.
A leaf with sole live edge $E_x$ can witness demands of total weight
at most the right side of \eqref{eq:criterion}. The assertion follows
either by summing or directly from Proposition~\ref{p:general}.
\end{proof}

There is a useful freedom in this argument. The probability of each
precise live list was bounded below by averaging over its possible
starting points. Any convex combination gives a valid bound. In
particular one may assign a list entirely to a distinguished type of
incidence when these types are disjoint. The following formulation
also allows nonuniform incidence weights.

\begin{lemma}\label{l:allocation}
For every nonempty $A\subseteq B_i$ choose numbers $\theta(A,x)\ge0$
for $x\in A$ with $\sum_{x\in A}\theta(A,x)\le1$. Then for a
nonprivate $i$,
\begin{align*}
 \sum_U S_i(U)
 &\ge \sum_{x\in B_i}N_i(\{x\})
 \sum_{A\ni x} \theta(A,x)
 \biggl(\sum_{y\in B_i\setminus A}q_{iy}\biggr)
 \prod_{z\in A\setminus\{x\}}c_z .
\end{align*}
The same conclusion holds if the inner weight is replaced by any
nonnegative lower bound for the unallocated supply per account with
live list $A$.
\end{lemma}
\begin{proof}
Multiply the comparison from $\{x\}$ to $A$ by the indicated
nonnegative weight and $\theta(A,x)$, then sum over $x$ and $A$.
On the image side the sum of coefficients at each list is at most
one. The proof uses only the given lower bound for available supply.
\end{proof}

\subsection{A closed form and large generators}

If $c_y\ge c>0$ for all the other incidences at $i$, then
$K_i(x)\ge f_c(b_i)$, where
\begin{align}
 f_c(b)
 &=\sum_{j=0}^{b-1}\binom{b-1}{j}
       \left(\frac1{j+1}-\frac1b\right)c^j \notag\\
 &=\frac{(1+c)^b-1}{cb}-\frac{(1+c)^{b-1}}b
   =\frac{(1+c)^{b-1}-1}{cb}.\label{eq:f}
\end{align}
The first term on the second line follows from
$\binom{b-1}j/(j+1)=\binom b{j+1}/b$. The expression is increasing
in $b$ because it is the sum of $1,(1+c),\ldots,(1+c)^{b-2}$
divided by $b$. One may include an initial zero in this average.

\begin{corollary}\label{c:large}
Let $k_x\le k$ for all points, where $k\ge2$, and set
$c=(2^{k-1}-1)^{-1}$. If every nonprivate vertex satisfies
$f_c(b_i)\ge(k-1)/2$, then
\[
 \frac1{|V|}\sum_i\frac1{b_i}\sum_{x\in B_i}p_x\ \ge\ \frac12.
\]
\end{corollary}
\begin{proof}
Take all $w_i=1$ in Proposition~\ref{p:kernel}.
\end{proof}

For $k=5$ the bound holds for $b_i\ge23$. Indeed it suffices at
$23$ to have $(16/15)^{22}\ge 1+46/15$. In the binomial expansion,
the terms through degree four give
\[
 1+\frac{22}{15}+\frac{231}{225}+
 \frac{1540}{3375}+\frac{7315}{50625}.
\]
The sum exceeds $1+46/15$ by direct comparison over the common
denominator $50625$. Thus a large-size range complements the bounded
interval in Theorem~\ref{t:five}. The two sufficient tests have
different hypotheses on mixed systems.

For general $k$ one may give an asymptotic sufficient size closer
to the threshold of \eqref{eq:f} than a constant multiple of
$2^k\log k$. All logarithms in the next result are natural.

\begin{corollary}\label{c:asymptotic}
Set $N=2^{k-1}$. For $k\ge3$ a sufficient condition in
Corollary~\ref{c:large} is
\[
 b_i\ge 1+N\bigl(\log k+\log\log k+2\bigr)
\]
at each nonprivate vertex. Moreover the smallest integer $b$ satisfying
$f_{1/(N-1)}(b)\ge(k-1)/2$ obeys
\[
 \frac{b-1}{N}=\log k+\log\log k-\log 2+o(1)
 \quad(k\longrightarrow\infty).
\]
\end{corollary}
\begin{proof}
Write $t=(b-1)/N$ and $c=1/(N-1)$. Since
$\log(1+c)\ge c/(1+c)=1/N$, the numerator in \eqref{eq:f}
is at least $e^t-1$. Its denominator is
$c+(1+c)t\le(1+4t)/3$. Put $L=\log k\ge1$ and
$t_0=L+\log L+2\le4L$. At this value
\[
 e^{t_0}-1=e^2 k L-1\ >\ \frac{k-1}{6}(1+16L).
\]
For $t\ge t_0$ the derivative $e^t$ exceeds $2(k-1)/3$.
This proves the first assertion.

For the more precise estimate fix a real $a$ and take $b$ within one
unit of $1+N(L+\log L+a)$. Then $t=L+\log L+a+O(1/N)$.
Using $N\log(1+c)=1+O(1/N)$ gives
\[
 \frac{(1+c)^{b-1}-1}{kL}=e^a+o(1),\qquad
 \frac{cb}{L}=1+o(1).
\]
Thus $f_c(b)/k$ tends to $e^a$. Take first $a<-\log 2$ and then
$a>-\log 2$ and use monotonicity. The conclusion follows by bringing
both choices arbitrarily close to $-\log 2$.
\end{proof}

This locates the threshold of the particular sufficient inequality.
It is not a necessary size condition for abundance. Even for degree
four, the next arguments remove the size requirement altogether.

\section{Two deletions and their inverse multiplicities}\label{s:moves}

We next develop both transfers used in the proofs for degrees four
and five. We state the argument with a designated set of vertices
$P\subseteq V$ taking part. In degree five this set will be all
vertices. In degree four it will consist of the vertices with at
most thirteen incidences. Vertices outside $P$ will contribute by
a separate use of Proposition~\ref{p:kernel}.

\subsection{Local notation}

At $i\in P$ call an incident edge \emph{ordinary} if it contains at
least two vertices of $P$, and \emph{special} otherwise. This
distinction is fixed before the state is chosen. Singleton edges are
always special. Write $r_i$ for the number of ordinary incidences of
$i$. At an account of a nonleaf $i\in P$, use the abbreviations
\[
 \begin{array}{ll}
 b=b_i,\quad r=r_i,\quad d=d_i(U),&
 I=\#\{\text{missing ordinary incidences}\},\\
 J=\#\{\text{missing special incidences}\},&
 m=\#\{\text{live edges with leaves}\},\\
 m_o=\#\{\text{ordinary edges in }m\},&
 h=\#\{\text{leaf-free live ordinary edges}\}.
 \end{array}
\]
In particular
\begin{equation}\label{eq:book}
 I+J=b-d,\qquad h=r-I-m_o .
\end{equation}
We call an edge counted in $m$ a witnessing edge at $i$.
A vertex can have several witnesses on one witnessing edge. The
variable $h$ counts edges, so it does not distinguish their lengths.

When a demand remains after contributions from leaves, we will obtain
part of the amount by charging other accounts for missing incidences.
The source will mean the original account in need of weight. The
receiving account for a charge is the one whose supply funds it.
Thus the weight flows back to the source.

\subsection{Deleting the leaves of one edge}

\begin{lemma}\label{l:leaf}
Let $i$ have $d\ge3$ and let $E$ be a witnessing edge at $i$.
Remove all leaves on $E$ to form $U'$. Then $U'$ is a state,
$E$ is the only lost live edge, and at $i$ one has
\[
 d'=d-1,\qquad m'=m-1,\qquad
 m_o'=m_o-\mathbf 1_{\{E\ {\rm ordinary}\}}.
\]
The receiving incidence $(U',i,E)$ determines the original state.
\end{lemma}
\begin{proof}
Every removed vertex has $E$ as its only live edge. Each surviving
endpoint of $E$ has another live edge, and vertices off $E$ lose no
live incidence. This proves validity and the formula for $d'$.
For any other live edge through $i$, none of its vertices except $i$
lies on $E$, by linearity. Those other vertices keep their live
degrees, while $i$ remains a nonleaf. The status of that edge as a
witnessing edge is therefore unchanged. Lastly $U=U'\cup E$.
\end{proof}

Two consequences will be used repeatedly. Suppose a charge is made
only from a source with one ordinary witnessing edge and no special
witnessing edge. It can reach only an account with $m'=0$. If it is
made instead from a source with exactly two witnessing edges, both
ordinary, its recipient has $m'=m_o'=1$. This separates the two
capacities even at the same vertex and the same number of missing
incidences. Also, if the charge from the first type of source is
$a_I$, the recipient uses index $I'-1$ to determine the requested
amount. These statements concern a specified missing incidence.
Distinct missing incidences of the same account can receive charges
simultaneously.

The restriction $d\ge3$ has a particular purpose. At $d=2$ the
surviving vertex $i$ could become a leaf. The supply of such a leaf
will already have been assigned elsewhere. Excluding these sources
keeps the two uses of the leaf's weight separate.

\subsection{Deleting the centre as well}

For each ordinary edge fix a cyclic order of its vertices in $P$.
There are at least two of them, so a successor is distinct from its
predecessor. Fix a constant $\lambda>0$. Consider sources $(U,j)$
where $j\in P$ is nonprivate, $d_j(U)\ge3$ and
$m_j=m_{o,j}=1$. Write $E$ for the unique witnessing edge. Delete
$j$ and every leaf on $E$, obtaining $U''$.

\begin{lemma}\label{l:centre}
The resulting set $U''$ is a state. For each of the $h_j$ ordinary
live edges $H$ at $j$ without leaves, let $i$ be the successor of
$j$ on $H$. If $d_i(U)\ge3$, one may charge
\begin{equation}\label{eq:centre}
 \frac{\lambda}{I_j+1}
\end{equation}
to the missing incidence $(U'',i,H)$ for the benefit of the source.
For a fixed missing incidence the total of these charges is at most
$\lambda$. No such incidence can also receive a charge from
Lemma~\ref{l:leaf}.
\end{lemma}
\begin{proof}
A surviving nonleaf of $U$ loses at most one live edge. Indeed any
edge lost must contain $j$, since each removed leaf was on $E$
alone. Two edges through $j$ cannot both meet another fixed vertex.
All surviving leaves keep their edge, since a leaf on an edge through
$j$ would have been removed. Thus $U''$ is a state. The prescribed
recipient remains a nonleaf, and $H$ lacks exactly $j$.

Fix a receiving incidence and look at all possible original states.
The missing vertex of $H$ identifies $j$. Among the edges through $j$,
those lacking just $j$ in $U''$ are precisely the formerly live
edges through $j$ without leaves. The witnessing edge lacks at least
one additional vertex. An edge already missing in $U$ had a missing
vertex other than $j$, which cannot have been gained by deletion.
Consequently there are exactly $d_j(U)-1\ge2$ edges lacking just $j$.
Among ordinary edges their number is $h_j$.

There are exactly $r_j-h_j=I_j+1$ other ordinary edges through $j$,
and one must be the witnessing edge. Once that choice is made the
original state is $U''\cup E$. Thus the denominator in
\eqref{eq:centre} is determined by the receiving data and there
are at most that many antecedents. This proves the bound $\lambda$.

Finally, a charge to the same incidence from Lemma~\ref{l:leaf}
would restore $H$ by adding just $j$, with $j$ a leaf. Adding $j$
restores at least two edges, which rules this out.
\end{proof}

\subsection{The cost of successors of live degree two}

If the successor $i$ has $d_i(U)=2$, omit the charge in
Lemma~\ref{l:centre}. To keep a formula independent of which edges
were skipped, assign the skipped amount instead to the account
$(U,i)$ in the original state. Each ordinary live edge without leaves
has one predecessor of $i$. Therefore the total charged this way
to $(U,i)$ is at most
\begin{equation}\label{eq:skip}
 \lambda h_i\,\mathbf 1_{\{d_i(U)=2\}}.
\end{equation}
This argument uses the order on all the participating vertices of
that edge, including private vertices. A private vertex is allowed
as a successor. It will not be needed as a centre.

Consequently a qualifying source may count the full amount
\begin{equation}\label{eq:centregain}
 \frac{\lambda h}{I+1}
\end{equation}
provided all degree-two accounts budget the deduction
\eqref{eq:skip}. There is no deduction at the many accounts that
have $h=0$, even if their live degree is two.

For clarity, the proof of \eqref{eq:skip} concerns the degree of
the successor in the original state. The multiplicity proof of
Lemma~\ref{l:centre} concerns the degree of the centre, also in the
original state. No degree-two charge in \eqref{eq:skip} is made to
the state resulting from deletion. These distinctions avoid using a
supply at live degree one twice.

\subsection{A reusable system of inequalities}

We formalize a sufficient test for the ordinary charges. Suppose each
ordinary incidence of a vertex has weight $u$ and that its special
incidences have already been budgeted separately. Suppose further
that remaining demands are bounded by $D$ if $m=m_o=1$, by $2e$
if $m=m_o=2$, and by zero in other cases. Use the following rules.
\begin{enumerate}[label=(\roman*)]
\item For $m=m_o=1$, $d\ge3$, use a leaf deletion of size $a_I$
and, if the vertex is a designated centre, the amount in
\eqref{eq:centregain}.
\item For $m=m_o=2$, $d\ge3$, use leaf deletion on each witnessing
edge with charge $e$.
\item At $d=2$ make neither request. At all degrees accept the
deduction \eqref{eq:skip} when applicable.
\end{enumerate}
The numbers $a_j,e,u$ may depend on the vertex. The number
$\lambda$ is common to participants. Take $a_j\ge\lambda$ wherever
used. Define the following reserve per missing ordinary incidence,
with the value immaterial when $I=0$,
\begin{equation}\label{eq:reserve}
 R=\begin{cases}
 a_{I-1}&m=0,\\
 \max(e,\lambda)&m=m_o=1,\\
 \lambda&\text{otherwise}.
 \end{cases}
\end{equation}

\begin{proposition}\label{p:transfer}
These charges are funded if $R\le u$ and the local inequalities
below hold. Write $T$ for the net contribution from special
incidences, after any separate uses and transfers.
\begin{align}
 I(u-R)+T+a_I+\frac{\lambda h}{I+1}
     &\ge D && (d\ge3,\ m=m_o=1),\label{eq:single}\\
 I(u-R)+T
     &\ge 0 && (d\ge3,\ \text{other cases}),\label{eq:other}\\
 I(u-R)+T-\lambda h
     &\ge D\mathbf 1_{\{m=m_o=1\}}
          +2e\mathbf 1_{\{m=m_o=2\}}
       && (d=2).\label{eq:two}
\end{align}
In \eqref{eq:single} omit the last summand on the left for a
vertex which is not a designated centre. Any additional nonnegative
lower bound for the slack in one of these inequalities remains
available for further payments.
\end{proposition}
\begin{proof}
By Lemma~\ref{l:leaf} the two possible kinds of leaf deletions reach
different values of $m$. Neither can coincide on an incidence with a
centre deletion. Lemma~\ref{l:centre} and \eqref{eq:skip} then show that
the ordinary supply retained after funding all charges is at least
$I(u-R)-\lambda h\mathbf 1_{\{d=2\}}$. Add the amounts requested by
the account itself and use the bounds on its residual demand. For
two witnessing edges and $d\ge3$, the two requests exactly cover
the upper bound $2e$. This yields the three displayed inequalities.
\end{proof}

One may omit unused charges or use an upper bound in a branch of
\eqref{eq:reserve}. In particular if $e=0$, the second branch
still includes the possible centre charges of size $\lambda$.
In checking a vertex not used as a centre we must still budget the
charges it can receive as a successor.

\section{The interval at degree five}\label{s:five}

We now apply the transfers with $P=V$. The only special edges are
singletons. The range $5\le b\le14$ permits the choice
$\lambda=1/26$ throughout. We begin with the leaf payments, and
then check the two types of vertex separately.

\subsection{An edge of size at most five}

Give every nonprivate vertex of size $b$ the weights
\begin{equation}\label{eq:fiveweights}
 u=\frac1{b-1},\qquad w=\frac b{b-1}.
\end{equation}
Each incidence has weight $u$. A private vertex has weight $11/20$,
with zero on one fixed singleton incidence and the rest equally
divided among the $b-1$ other incidences. Every leaf on a
nonsingleton edge is nonprivate and supplies one.

On an edge with at least one leaf, pay $1/4$ to each nonleaf.
If there are two or more leaves, also pay the full half-weight to
each leaf. With one leaf there are at most four nonleaves. With
$\ell\ge2$ leaves the half-weight per leaf is at most $5/8$, and
\[
 \frac58\ell+\frac{5-\ell}{4}\le\ell
 \qquad(\ell\ge2).
\]
This verifies all the payments, including those for blocked leaves.

At a nonprivate nonleaf $r=b$ and $J=0$. The residuals in
Proposition~\ref{p:transfer} can be taken to be
\begin{equation}\label{eq:fiveD}
 D=\frac14+\frac u2,\qquad e=\frac u4.
\end{equation}
Indeed the half-weight is $1/2+u/2$, so that one edge leaves $D$,
two leave $u/2$, and three suffice. There are no special charges.

\subsection{Private vertices at degree five}

A private nonleaf has half-weight $11/40$. Its only possible residual
is $1/40$ for $m=1$. With at least one private singleton live, a
witnessing edge must be ordinary, and a private vertex is never used
as a centre. Choose $a_j=\lambda$ for all $j$ and $e=0$.
The incidence weight away from the fixed singleton is
\[
 u_*=\frac{11}{20(b-1)}.
\]
It is at least $\lambda$ since $b\le14$. At $d\ge3$ a leaf deletion
alone pays any residual, since $\lambda>1/40$. Missing singleton
incidences at an included vertex are impossible.

At $d=2$ there is at least one live private singleton, so $h\le1$,
and a witnessing edge and a skipped charge cannot occur together.
The retained amount before a possible skipped charge is
\begin{equation}\label{eq:private5}
 (b-2)\left(\frac{11}{20(b-1)}-\frac1{26}\right).
\end{equation}
It suffices that this be at least $1/26$. The function is concave
in $b$ since $(b-2)/(b-1)=1-1/(b-1)$ is concave. At $b=5$ it is
$3(11/80-1/26)>1/26$, and at $b=14$ it is $12/260>1/26$.
This also covers a private vertex with multiple singleton edges.

\subsection{Reserving for deletion at nonprivate vertices}

At a nonprivate vertex use
\[
 a_j=\begin{cases}
 u & j<b-3,\\
 u-2\lambda/(b-2)& j\ge b-3 .
 \end{cases}
\]
In fact a source with $d\ge3$ has $I\le b-3$, so the second
branch is needed only at $I=b-3$. The reduction at this endpoint
leaves room for skipped charges when the receiving degree is two.
All $a_j$ lie between $\lambda$ and $u$, since $u\ge2\lambda$
and $b-2\ge3$. Put $L=\max(u/4,\lambda)$.

For $d=2$ there are $b-2$ missing incidences. When $m=0$ their
retained supply is $2\lambda$, enough even for $h=2$.
When $m=2$ we have $h=0$ and need $u/2$, which is covered by
$(b-2)(u-\lambda)\ge(b-2)u/2$. When $m=1$, $h=1$ and it suffices
to check
\begin{equation}\label{eq:5d2}
 (b-2)(u-L)-\lambda\ge\frac14+\frac u2.
\end{equation}
For $5\le b\le7$ one has $L=u/4$. On subtracting the right side
we get
\[
 \frac12-\frac{5}{4(b-1)}-\lambda>0.
\]
For $8\le b\le14$ one has $L=\lambda$. The difference becomes
\[
 \frac34-\frac{3}{2(b-1)}-(b-1)\lambda.
\]
This is concave and positive at $8$ and $14$. Hence
\eqref{eq:5d2} holds over the interval.

\subsection{One witnessing edge at higher live degree}

For $d\ge3$ all that remains is \eqref{eq:single}, namely
\begin{equation}\label{eq:5goal}
 I(u-L)+a_I+\lambda\frac{b-I-1}{I+1}
 \ \ge\ \frac14+\frac u2.
\end{equation}
When $I=b-3$ the first term suffices. For $5\le b\le7$ this is
$3(b-3)/(4(b-1))$, which is at least the right side starting
at equality for $b=5$. For $8\le b\le14$ subtract the right side
from $(b-3)(u-\lambda)$ to get
\[
 \frac34-\frac{5}{2(b-1)}-(b-3)\lambda.
\]
Concavity and the two endpoints prove positivity.

Now let $I<b-3$. If $5\le b\le7$ and $I=0$, the desired inequality
becomes
\[
 \frac{1}{2(b-1)}+(b-1)\lambda\ge\frac14,
\]
which follows by the arithmetic-geometric mean inequality since
$2\sqrt{\lambda/2}>1/4$. For $I\ge1$ in these sizes, $I(u-L)+u$
is at least $7u/4$. This suffices for $b\le6$. At $b=7$ the
only remaining value is $I=1$, where the last term $5\lambda/2$
is greater than the shortfall $1/24$.

For $8\le b\le14$ put $t=I+1$. Since $L=\lambda$ and $a_I=u$,
the left side of \eqref{eq:5goal} is
\begin{equation}\label{eq:5am}
 (u-\lambda)t+\frac{b\lambda}{t}.
\end{equation}
For $8\le b\le13$ its arithmetic-geometric mean bound suffices.
After squaring and clearing positive denominators the required
inequality is
\begin{equation}\label{eq:5poly}
 16 b(27-b)(b-1)\ \ge\ 169(b+1)^2 .
\end{equation}
The difference is a cubic with second derivative
$558-96b$, negative on this interval. At $8$ the two sides are
$17024$ and $13689$, and at $13$ they are $34944$ and $33124$.

At $b=14$ the integrality of $t$ is useful. Here $u=2\lambda$,
and after division by $\lambda$ the condition becomes
\[
 t+\frac{14}{t}\ge\frac{15}2 .
\]
Its equivalent form $(2t-7)(t-4)\ge0$ holds for every positive
integer $t$. This last check would be lost by treating $t$ as
continuous.

\begin{proof}[Proof of Theorem~\ref{t:five}]
The edge payments settled all demands at leaves. For private vertices
the retained supplies and the transfers were checked in
\eqref{eq:private5} and the surrounding argument. At nonprivate
vertices, \eqref{eq:5d2} and the other degree-two checks prove
\eqref{eq:two}. Inequality~\eqref{eq:5goal} proves
\eqref{eq:single}, while \eqref{eq:other} follows from nonnegative
retained supply. Proposition~\ref{p:transfer} funds the required
charges, so Proposition~\ref{p:account} proves abundance.
\end{proof}

\section{Weights for degree four}\label{s:fourweights}

We turn to Theorem~\ref{t:main}. Suppose first that the family has
no singleton or two-element member. By Lemma~\ref{l:triple} we may
also assume that a point lies in at most two generators of size
three. Repeated private points are retained, and the numbers $b_i$
are the original sizes. The restriction on triples is imposed on
these same sizes.

\subsection{The division by size}

Call a vertex \emph{low} if $3\le b_i\le13$ and \emph{high} if
$b_i\ge14$. We use $P$ equal to the low vertices in
Section~\ref{s:moves}. Thus an ordinary edge has at least two low
vertices. A special edge at a low vertex has only high vertices as
other endpoints. An edge entirely among high vertices will need no
classification. Put
\[
 \lambda=\frac1{24}.
\]
All high vertices have weight $1/2$ divided uniformly among their
incidences. A private low vertex has weight $11/20$, with zero on one
chosen singleton and equal weights on the other incidences.

For nonprivate low vertices the weights depend on $b$ and $r$, the
number of ordinary incidences. Let $u$ be the weight on each ordinary
incidence and let $v_*$ denote the total on the special incidences.
Whenever there are special incidences divide $v_*$ equally among
them. We use the following table.
\begin{equation}\label{eq:fourweights}
\begin{array}{c|ccc}
 \text{condition}&w&u&v_*\\ \hline
 b=3&3/2&1/2&(3-r)/2\\
 b\ge4,\ r=0&4/3&\text{--}&4/3\\
 b\ge4,\ r=1&3/2&1/2&1\\
 b\ge4,\ r=2&17/12&5/12&7/12\\
 b\ge4,\ r=3&4/3&1/3&1/3\\
 b\ge4,\ r=4&4/3&1/3&0\\
 5\le r\le13&r/(r-1)&1/(r-1)&0
\end{array}
\end{equation}
In particular $w=ru+v_*$ with the ordinary term interpreted as zero
when $r=0$. A zero special weight does not indicate deletion of the
edge. It can still affect live degrees, states, and the availability
of other transfers.

The largest half-weight at a low vertex is $3/4$. Each incidence of
a nonprivate low vertex has weight at most $w-1$. This is immediate
for ordinary incidences from the table. For special incidences of
sizes $b\ge4$ and $r=0,1,2,3$ the weights are respectively
\[
 \frac4{3b},\qquad \frac1{b-1},\qquad
 \frac7{12(b-2)},\qquad \frac1{3(b-3)} .
\]
They are at most $1/3,1/3,7/24,1/3$, respectively. Hence every low
leaf of a nonsingleton edge supplies at least one.

\subsection{Why the large vertices can be treated separately}

At a nonprivate high vertex the sum of all supplies, over all states,
is at least $7/6$ times the number of its leaf occurrences. Indeed
all $c_y$ in \eqref{eq:kernel} are at least $1/7$. By
Proposition~\ref{p:kernel} and \eqref{eq:f} it suffices that
$f_{1/7}(14)\ge7/3$. This is the inequality
\[
 \frac12\big((8/7)^{13}-1\big)\ge\frac73,
 \quad\text{or equivalently}\quad
 3\cdot8^{13}\ge17\cdot7^{13}.
\]
For an integer check, the two sides are $1649267441664$ and
$1647113176919$. Monotonicity proves the assertion for every larger
size.

We pool these supplies separately at each high vertex and assign
$7/6$ to each leaf occurrence there. High private vertices have no
such occurrences on nonsingleton edges. No later transfer in
Section~\ref{s:moves} will use a high account, even if a high vertex
is present on an ordinary edge. Its own demand, whenever it is
blocked, is only $1/4$ and will be paid by leaves. Thus the pooled
estimate does not presume that a high vertex is never blocked.

\subsection{The prices of ordinary and special witnesses}

For a live edge carrying leaves the following payments will be made.
\begin{enumerate}[label=(\alph*)]
\item If there are at least two leaves, pay every leaf on the edge
its full half-weight. A single leaf has no demand of its own.
\item Pay every high nonleaf on the edge $1/4$.
\item At a low nonleaf on an ordinary edge, pay $1/3$ if its
generator has size three and $1/4$ otherwise.
\item At a low nonleaf on a special edge pay $2/3$.
\end{enumerate}
On a singleton edge there is nothing to pay. On a special edge with
a low leaf, all other endpoints are high, so rule (d) is used only
when all leaves on the edge are high.

To prove that these payments fit, we need two additions to a low
leaf's own supply. These apply only at nonprivate low vertices with
$b\ge4$ and only to a leaf on an ordinary edge. Assign an extra
\begin{equation}\label{eq:bonuses}
 \eta_1=\frac1{12}\quad(r=1),\qquad
 \eta_2=\frac1{24}\quad(r=2)
\end{equation}
to each such occurrence. We will fund exactly these two sums from
unused supplies of nonleaves of the same vertex. For now regard
\eqref{eq:bonuses} as amounts still to be justified. All balance
checks below will include these amounts, so the eventual proof does
not require that a loan be counted twice.

\begin{lemma}\label{l:payments}
Given \eqref{eq:bonuses}, the payments (a)--(d) fit within the
assigned leaf supplies. They pay all blocked leaves and all blocked
high vertices.
\end{lemma}
\begin{proof}
On a special edge with one low nonleaf, a single high leaf can pay
$2/3+2(1/4)=7/6$. With two high leaves, each has $7/6-1/4=11/12$
after paying itself. This suffices even if a high nonleaf is also
present. With three high leaves it suffices as well. If there is no
low nonleaf on a special edge or if all vertices are high, the only
nonleaf payments are $1/4$ each. One leaf supplies at least one.
With at least two leaves, each has at least $1-3/4=1/4$ after its
own payment and there are at most two nonleaves.

On an ordinary edge, a single leaf covers at most three nonleaves
at a price at most $1/3$ each. With at least three leaves their
remaining supply is at least $3/4$ and there is at most one
nonleaf. Consider two leaves. Each retains at least $1/4$, and
each retains at least $1/3$ unless it is a vertex of size three.
For this last assertion, high leaves retain $11/12$, and ordinary
low leaves of size at least four with $r\ge3$ have $w\le4/3$.
For $r=1,2$ respectively the amounts after the additional
allocations are
\[
 1-\frac34+\frac1{12}=\frac13,\qquad
 1-\frac{17}{24}+\frac1{24}=\frac13 .
\]

Let $\ell_3$ be the number of the two leaves with generator size
three, and $n_3$ the number of nonleaves with that size. There
are at most two generators of size three on this edge, whence
$n_3\le2-\ell_3$. The available weight for nonleaves is at least
$1/2+(2-\ell_3)/12$. Their cost is at most $1/2+n_3/12$.
This is the one use of the local configuration lemma in the count.

Each blocked leaf is on an edge with another leaf. Each blocked
high nonleaf has at least one edge with a leaf and needs only
$1/4$. This proves the final assertion.
\end{proof}

\section{The charges left by the leaf payments}\label{s:fourrules}

We specify all remaining transfers before checking the balances.
The vertices in this section are low nonleaves. A witnessing edge
means a live edge carrying at least one leaf other than the vertex
under consideration. The numbers $m,m_o,I,J,h$ are those in
Section~\ref{s:moves}.

\subsection{Residuals}

Let $p$ stand for the price paid to this nonleaf by one ordinary
witnessing edge. It is $1/3$ for $b=3$ and $1/4$ otherwise. If only
ordinary edges witness the obstruction, a single witness leaves
residual $D=(w/2-p)_+$ and two leave $2e=(w/2-2p)_+$, where
$y_+=\max(y,0)$. Three always suffice. For a single special
witness the residual is $s=(w/2-2/3)_+$. If there is a special
witness and any second witnessing edge, the cost is already covered.
These statements use the whole half-weight as a bound for demand
and allow excess payments to be discarded.

For a private vertex use the upper bound $p\ge1/4$, hence
$D\le1/40$ and $e=s=0$. For nonprivate vertices the values are
as follows. A dash marks a case that cannot arise.
\begin{equation}\label{eq:residual}
\begin{array}{c|ccc}
 \text{condition}&D&e&s\\ \hline
 b=3&5/12&1/24&1/12\\
 b\ge4,\ r=0&\text{--}&\text{--}&0\\
 b\ge4,\ r=1&1/2&0&1/12\\
 b\ge4,\ r=2&11/24&5/48&1/24\\
 b\ge4,\ r=3,4&5/12&1/12&0\\
 5\le r\le13&1/4+u/2&u/4&0
\end{array}
\end{equation}
For $r=1$ there cannot be two ordinary witnesses on different
edges. This is why we can put $e=0$ in that row even though its
half-weight is $3/4$.

\subsection{Ordinary transfers}

Every nonprivate low vertex is eligible as a centre under the
conditions of Lemma~\ref{l:centre}. A private low vertex may only
use the leaf deletion. All low vertices participate as successors and
pay \eqref{eq:skip} at degree two. We take $a_j$ as follows.
\begin{equation}\label{eq:foura}
\begin{array}{c|c}
 \text{condition}&a_j\\ \hline
 \text{private}&1/24\\
 b=3\ \text{nonprivate}&5/12\\
 b\ge4,\ r=1\ \text{nonprivate}&1/2\\
 b\ge4,\ r=2\ \text{nonprivate}&5/12\\
 b\ge4,\ r=3,4\ \text{nonprivate}&
      \begin{cases}1/3& j=0,\\ 1/4&j\ge1,\end{cases}\\[2pt]
 5\le r\le13\ \text{nonprivate}&
      \begin{cases}u&j<r-3,\\
         u-2\lambda/(r-2)&j\ge r-3 .
      \end{cases}
\end{array}
\end{equation}
When $r=0$ there is no missing ordinary incidence and no ordinary
witness. This includes cases where an entry for a private vertex or
a vertex of size three is written but is never used.

Use reserve \eqref{eq:reserve} with the values of $e$ given above.
All entries $a_j$ are at least $\lambda$ and at most the ordinary
incidence weight. For $r\ge5$ this uses
$u\ge1/12=2\lambda$ and $r-2\ge3$. For a private vertex it uses
$11/[20(b-1)]\ge11/240>1/24$. The second branch of
\eqref{eq:reserve} also lies between $\lambda$ and the incidence
weight. Thus all reserves are taken from actual missing weight.

\subsection{Special transfers}

Only three rows in \eqref{eq:residual} have $s>0$. A special
incidence in any of those rows, when present, has weight at least
$s$. For size three the weight is $1/2$. For the next two rows
with positive $s$ the bounds follow from $b\le13$,
\[
 \frac1{b-1}\ge\frac1{12},\qquad
 \frac7{12(b-2)}\ge\frac7{132}>\frac1{24}.
\]
If $m=1$, $m_o=0$ and $J\ge1$, use $s$ of this supply at the
account itself. If $m=1$, $m_o=0$, $J=0$ and $d\ge3$, delete
the leaves of the special witnessing edge as in Lemma~\ref{l:leaf}
and request $s$ from the resulting account at the same vertex.
It has $m'=0$, $J'=1$ and is still a nonleaf. The unique missing
special incidence identifies the source, so it suffices to reserve
$s$ once at each such recipient. In particular a vertex with its
own witnessing edge never pays this special reserve.

For a unified expression let $Q$ denote the weight of missing
special incidences. The net amount $T$ used in the ordinary balance
tests is
\begin{equation}\label{eq:specialT}
 T=Q-s\mathbf 1_{\{m=0,\ J=1\}}
      -s\mathbf 1_{\{m=1,\ m_o=0,\ J\ge1\}}.
\end{equation}
It is nonnegative. The only remaining special demand that needs
checking separately is
\begin{equation}\label{eq:specialexception}
 m=1,\quad m_o=0,\quad J=0,\quad d=2,\quad s>0.
\end{equation}
In this case the right side of \eqref{eq:two} must be increased
by $s$. There is no request from a nonleaf of degree two to a
leaf account. In all other cases \eqref{eq:single}--\eqref{eq:two}
are the required inequalities with $T$ from \eqref{eq:specialT}.

\subsection{Accounts reserved for the two extra leaf payments}

To fund \eqref{eq:bonuses}, we will need the following residual
capacities after all transfers just specified. The statements henceforth
refer only to nonprivate vertices of size at least four. A live list
consisting of exactly one ordinary edge and $j$ special edges will
be called a list of type $(1,j)$ in this section and
Section~\ref{s:pool}. The ordinary edge is specified when counting
individual lists.
\begin{equation}\label{eq:slacktable}
\begin{array}{c|c|c}
 r & \text{type of live list}&
 \text{unused supply required per account}\\ \hline
 1&(1,1)&1/6\\
 1&(1,2)&1/4\\
 2&(1,1)&7/48
\end{array}
\end{equation}
The table requires the same lower bound regardless of which of the
live edges carry leaves. This uniformity is needed because adjoining
special edges can change the live degrees of other vertices. In
particular a leaf on the original ordinary edge need not remain a
leaf after adjoining more edges.

\section{Small ordinary degrees and the two extra payments}\label{s:pool}

We verify \eqref{eq:single}--\eqref{eq:two}, the special exception
\eqref{eq:specialexception} and the additional amounts
\eqref{eq:slacktable} for the relevant low vertices. We treat the
private vertices first, since dividing them by $r$ would introduce
unnecessary cases.

\subsection{Private vertices}

The fixed private singleton is live whenever the vertex is present.
All missing incidences have weight $u_*=11/[20(b-1)]$, and at most
$\lambda$ of each is reserved. There is no special demand. At
$d\ge3$ a leaf deletion funds any residual at $m=m_o=1$, since
$\lambda>1/40$. At $d=2$ we have $h\le1$ and if there is an
ordinary witness then $h=0$. It suffices to show
\[
 (b-2)\left(\frac{11}{20(b-1)}-\frac1{24}\right)\ge\frac1{24}.
\]
The left side is concave on $[3,13]$. At $3$ it is $11/40-1/24$,
and at $13$ it is $11/240$, both at least $1/24$. The same inequality
applies when one or both of the live edges are singletons.

\subsection{Size three}

Suppose $b=3$ and the vertex is nonprivate. At $d=3$ there are no
missing incidences. A single ordinary witness requests $5/12$ by
leaf deletion. Two ordinary witnessing edges request $1/24$ each,
and a special witnessing edge alone requests $1/12$ if needed.
These requests cover the respective bounds in \eqref{eq:residual}.
No degree-two deduction is made here.

At $d=2$ there is just one missing incidence, of weight $1/2$.
When $m=0$, an ordinary missing incidence reserves $5/12$, leaving
$1/12=2\lambda$. A special one reserves at most $1/12$, also leaving
enough for $h\le2$. When $m=m_o=1$, the reserve is at most
$1/24$ and $h\le1$. Hence
\[
 \frac12-\frac1{24}-\frac1{24}=\frac5{12}=D .
\]
When both witnessing edges are ordinary, the demand is only $1/12$
and $h=0$. For a special witness alone the residual is at most
$1/12$ and is covered either by its own missing special weight or
by the missing ordinary incidence with reserve $\lambda$. There is
room for a deduction of $\lambda$ as well. A special witness with
any other witness leaves no demand. This covers all possible degrees
and all $r$ in this size.

\subsection{No ordinary edge}

Let $b\ge4$. When $r=0$ and the vertex is nonprivate, every
witnessing edge is special. Its price $2/3$ covers the whole demand.
There is no possible ordinary reserve or skipped charge. No part of
the additional table \eqref{eq:slacktable} concerns this case.

\subsection{One ordinary edge}

Take $r=1$ with $b\ge4$ and a nonprivate vertex. Here the special
weight is spread over $b-1$ incidences and totals one. At $d\ge3$
the sole ordinary witnessing edge, if it is the only witness,
requests $1/2$ by leaf deletion and is paid in full. Other cases
use nonnegative retained supply and the special rules. At $d=2$
we have $J\ge b-3\ge1$, so the exception
\eqref{eq:specialexception} cannot occur.

If the ordinary edge is missing at $d=2$, then $h=0$ and there
is no ordinary residual. If it is live the list has type $(1,1)$.
The special supply is
\[
 Q=\frac{b-2}{b-1}\ge\frac23.
\]
There is no special reserve for $m=0$ since $J\ge2$. With an
ordinary witness alone, $h=0$ and the own demand is $1/2$.
In the remaining cases the special expense is at most $1/12$ and
the deduction at most $1/24$. Thus the slack is at least $1/6$
in every case.

For a list of type $(1,2)$, $d=3$ and $Q=(b-3)/(b-1)\ge1/3$.
A sole ordinary witness is paid by leaf deletion, and all special
expenses at this account together are at most $1/12$. No ordinary
incidence is missing and no deduction occurs. We have at least
$1/3-1/12=1/4$ available. This proves the first two lines of
\eqref{eq:slacktable}.

\subsection{Two ordinary edges}

Take $r=2$ with $b\ge4$ and a nonprivate vertex. The ordinary weight
per incidence is $5/12$, the special total is $7/12$, and a sole
ordinary witness leaves $11/24$. At $d\ge3$, when there is such a
witness and $I=0$, the other ordinary edge is live and without
leaves. The leaf deletion and the centre deletion therefore give
\[
 a_0+\lambda=5/12+1/24=11/24 .
\]
When $I=1$, the retained ordinary supply alone adds $5/12-5/48$
to the same leaf deletion amount $5/12$, which more than suffices.
Other cases at this degree have nonnegative balances by the
specified transfers.

At $d=2$, if both ordinary edges are live, $Q=7/12$, $J=b-2\ge2$.
This covers even $11/24$ plus a skipped charge of $1/24$. For
$m=0$ there can be two skips but no own residual. Two ordinary
witnesses need $5/24$ and have no skips. If neither ordinary edge
is live there is no skipped charge. A special residual with $J=0$
is then covered by $2(5/12-\lambda)$ from the ordinary incidences,
since $m=1,m_o=0$ in that exception.

It remains to treat type $(1,1)$ and verify the final line of
\eqref{eq:slacktable}. The special supply is at least
\[
 Q=\frac7{12}\frac{b-3}{b-2}\ge\frac7{24}.
\]
When $m=m_o=1$, the reserve on the missing ordinary incidence is
$5/48$, and $h=0$. The retained supply after paying the demand is
at least
\[
 \frac5{12}-\frac5{48}+\frac7{24}-\frac{11}{24}
   =\frac7{48}.
\]
In every other case the special supply alone, after a possible
$1/24$ expense and a possible $1/24$ deduction, leaves at least
$5/24>7/48$. No further residual occurs, since both live edges
cannot be ordinary on this type of list. This proves the last line.

\subsection{Summing the spare amounts}

We now provide the two extra leaf payments without any further
assumptions about large ordinary degrees. Fix a nonprivate vertex
of size $b\ge4$ with $r=1$ or $2$. For each ordinary incidence $x$
let $N_i(\{x\})$ be its number of leaf occurrences. Adjoin $j$
of the $b-r$ special edges to one such state. All resulting lists
have exactly one ordinary incidence, which identifies $x$. Their
special incidences identify the chosen set of $j$ edges.
Lemma~\ref{l:add} gives at least
\[
 \binom{b-r}{j}7^{-j}N_i(\{x\})
\]
such accounts, because each added edge has at most three vertices
besides $i$. We use $j=1,2$ for $r=1$ and $j=1$ for $r=2$.
The image classes for distinct $x$ or distinct $j$ are disjoint.
Their guaranteed unused supplies from \eqref{eq:slacktable} may
therefore be added.

For $r=1$, since $b-1\ge3$, the available amount per original leaf
occurrence on the ordinary edge is at least
\[
 \frac3{7}\frac16+\frac3{49}\frac14
    =\frac{17}{196}>\frac1{12}.
\]
For $r=2$, since $b-2\ge2$, it is at least
\[
 \frac27\frac7{48}=\frac1{24}.
\]
These are exactly the lower bounds needed in \eqref{eq:bonuses}.
The estimate uses only unused supply from accounts of degree two
or three, and only at the specified vertex. No high vertex has
been charged and no leaf supply has been used a second time.

\section{The remaining balances at degree four}\label{s:big}

We finish the proof of Theorem~\ref{t:main}. All vertices left to
check are nonprivate, low, of size at least four and with at least
three ordinary incidences. A special witnessing edge alone pays the
full demand for these vertices, so $s=0$. In particular there are no
special transfer reserves here. We retain special weights when
they are needed.

\subsection{Three or four ordinary edges}

For $r=3$ or $4$ we have $u=1/3$, $D=5/12$ and $e=1/12$. The
reserves are $a_0=1/3$ and $a_j=1/4$ for $j\ge1$ for an account
with no witnesses, using index $I-1$ as usual. The reserve in an
account with just one ordinary witness is $1/12$ per missing
ordinary incidence. For $d\ge3$ the one-witness inequality
\eqref{eq:single} with $I=0$ follows from
\[
 \frac13+(r-1)\frac1{24}\ge\frac5{12}.
\]
With $I\ge1$ the term $I(1/3-1/12)$ and the leaf deletion $1/4$
give at least $1/2$. At this degree all other balances are
nonnegative, including when two ordinary witnessing edges supply
the two required leaf deletion transfers.

At $d=2$ first suppose that $I\ge2$. When $m=0$ the retained
ordinary weight is $I/12\ge1/6$, covering both possible skips.
With exactly one ordinary witness and no special witness we have
\[
 I(1/3-1/12)-\lambda h
   \ge \frac12-\frac1{24}>\frac5{12},
\]
since $h\le1$. With $m=m_o=2$ we retain at least
$2(1/3-1/24)$ and need only $1/6$. In the remaining cases there
is no own demand, and the ordinary reserve is just $\lambda$
per missing ordinary incidence.

The only way to have $I<2$ at $d=2$ is $r=3$, $I=1$, with both
live edges ordinary. All special weight $1/3$ is then available.
It covers two skips if $m=0$, or the whole demand $1/6$ if
$m=2$. If $m=1$, the retained ordinary weight $1/4$, together
with $1/3$ and after a deduction of $1/24$, exceeds $5/12$.
This completes these two rows.

\subsection{At least five ordinary edges}

Now $5\le r\le13$, $u=1/(r-1)$ and all the special weights are
zero. We have
\[
 D=\frac14+\frac u2,\qquad e=\frac u4,\qquad
 L=\max(e,\lambda).
\]
For convenience let $A=u-L$. We first establish
\begin{equation}\label{eq:bigkey}
 (r-3)A\ \ge\ D .
\end{equation}
For $5\le r\le7$ we have $L=u/4$, and multiplying by $4(r-1)$
gives $3(r-3)\ge r+1$. For $7\le r\le13$ we have $L=\lambda$,
and the difference in \eqref{eq:bigkey} is
\[
 \frac34-\frac{5}{2(r-1)}-\frac{r-3}{24}.
\]
This is concave, and at $7,13$ it is respectively $1/6$ and
$1/8$. Thus \eqref{eq:bigkey} holds throughout. Also
$A\ge\lambda$, since $u\ge2\lambda$ and $L$ is the larger of
$\lambda$ and $u/4$.

When $d=2$ at most two ordinary edges are live, so $I\ge r-2$.
If $m=0$, the reduction of $a_{I-1}$ in \eqref{eq:foura}
leaves
\[
 I\frac{2\lambda}{r-2}\ge2\lambda
\]
to cover the deduction $\lambda h$. With a single ordinary
witness and no special witness, $h\le1$, whence
\[
 IA-\lambda h\ge(r-2)A-\lambda\ge(r-3)A\ge D.
\]
With two ordinary witnesses, $h=0$ and the remaining amount
$I(u-\lambda)\ge(r-2)u/2$ certainly covers $u/2$. A special
witness leaves no demand and in this case the amount
$I(u-\lambda)$ covers even two skips.

At $d\ge3$ we verify \eqref{eq:single}. The required inequality is
\begin{equation}\label{eq:lowbig}
 IA+a_I+\lambda\frac{r-I-1}{I+1}\ge D.
\end{equation}
The numerator $r-I-1$ is $h$, even when some special edges are
live. For $I\ge r-3$ the inequality follows from
\eqref{eq:bigkey}. Otherwise $a_I=u$.

For $5\le r\le6$ and $I=0$, the difference between the two sides
is
\[
 \frac1{2(r-1)}+\frac{r-1}{24}-\frac14>0
\]
by the arithmetic-geometric mean inequality. For $I\ge1$ in these
two sizes we have $IA+u\ge7u/4\ge1/4+u/2$ since $u\ge1/5$.

For $7\le r\le13$ put $t=I+1$. The left side of
\eqref{eq:lowbig} becomes
\[
 (u-\lambda)t+\frac{r\lambda}{t}
 \ \ge\ 2\sqrt{r\lambda(u-\lambda)}.
\]
The last quantity is at least $D$ if
\begin{equation}\label{eq:fourpoly}
 r(25-r)(r-1)\ge9(r+1)^2 .
\end{equation}
Indeed $\lambda=1/24$ and $D=(r+1)/(4(r-1))$ give precisely this
inequality on squaring. The difference of the sides has second
derivative $34-6r$, which is negative throughout $[7,13]$.
The differences at $7$ and $13$ are $180$ and $108$ respectively.
This proves \eqref{eq:lowbig}. The remaining inequality
\eqref{eq:other} follows from nonnegative retained supply.

\subsection{Assembly of the argument}

\begin{proof}[Proof of Theorem~\ref{t:main}]
Lemma~\ref{l:small} removes sizes one and two, and
Lemma~\ref{l:triple} permits the bound of two triple generators per
point. Use the weights of Section~\ref{s:fourweights}. They have
positive total.

For each high vertex that is nonprivate we assigned its aggregate
supply to leaf occurrences, obtaining at least $7/6$ per such
occurrence. No high account participates in ordinary or special
deletion charges. All leaf accounts at low vertices on nonsingleton
edges have at least one unit of supply, and a leaf on a singleton
has no demand and witnesses none.

The two additions in \eqref{eq:bonuses} permit all the leaf
payments by Lemma~\ref{l:payments}. After those payments, residual
demand occurs only at low nonleaves. Ordinary charges to these
accounts use Proposition~\ref{p:transfer}, and special charges use
the rules leading to \eqref{eq:specialT}. Each special charge is
funded by a special incidence, independently of any charges received
on ordinary incidences.

Section~\ref{s:pool} and the present section verify every local
balance for these residual demands. In particular the exceptional
case \eqref{eq:specialexception} was checked at sizes three and at
$r\le2$, the only cases that could have $s>0$. The inequalities
leave the unused amounts in \eqref{eq:slacktable}. The last part of
Section~\ref{s:pool} assigns at most these amounts to the two
additions in \eqref{eq:bonuses}. Thus adding all supply inequalities
and all demand inequalities cancels the additions. The same
cancellation applies to every inter-account transfer, by the inverse
multiplicity bounds. The total original supply covers the total
original demand. Equation~\eqref{eq:master} now proves the theorem.
\end{proof}

The argument also gives information on strictness when its accounting
part applies. The only inequality in \eqref{eq:master} discarded for
the existence claim is the sum of probabilities of failed additions,
together with any unused supply. This permits a statement without
an error term from the distribution of live degrees.

\begin{corollary}\label{c:strict}
Assume the hypotheses of Theorem~\ref{t:five}, or those of
Theorem~\ref{t:main} with all generator sizes at least three and
no point in three generators of size three. Then either the generators
are disjoint or some point occurs in strictly more than half the rows.
For a nonprivate vertex the quantitative bound \eqref{eq:strict}
holds with the weights of the corresponding proof.
\end{corollary}
\begin{proof}
If some vertex is nonprivate, it has positive weight, and
Proposition~\ref{p:account} applies. Otherwise take one private point
of each generator. It records exactly whether that generator was
selected, so all representations as indexed subsets are unique.
A point in two or more generators then occurs with frequency at
least $3/4$. If there is no such point the generators are disjoint.
\end{proof}

For the disjoint case each point has frequency exactly $1/2$ with
the convention of including the empty union. If the empty union is
omitted, the conclusion is strict for every point that had frequency
exactly $1/2$ before its removal.

\section{A refinement for degree six}\label{s:six}

The costs for two witnessing edges have so far been paid by equal
transfers independent of the number of missing incidences at the
source. A refinement is to reduce these transfers when the source
already has ordinary supply available. The reduction is useful when
a single leaf can block five vertices.

\begin{theorem}\label{t:six}
Suppose $\mathcal B$ is linear, all $k_x\le6$ and all
$6\le b_i\le9$. Then there is an abundant point. If the generators
are not disjoint, some point occurs in strictly more than half the
rows.
\end{theorem}

\subsection{Two variations on the transfers}

The following observations justify the altered rules without changing
their multiplicities.

\begin{lemma}\label{l:variable}
In Proposition~\ref{p:transfer}, suppose a source with two ordinary
witnessing edges and no special witness, of live degree at least
three, requests $e_I$ on each of those edges, with $0\le e_I\le e$.
Then the middle branch of \eqref{eq:reserve} may be replaced by
$\max(e_{I-1},\lambda)$ when $I\ge1$. For such two-witness
sources the right side of \eqref{eq:other} must be replaced by
$2(e-e_I)$.
\end{lemma}
\begin{proof}
After leaf deletion the number of missing ordinary incidences
increases by precisely one, and $m=m_o=2$ changes to $m=m_o=1$.
The recipient therefore knows the index of the charge. Each source
receives $2e_I$ against a possible demand $2e$, giving the indicated
change in \eqref{eq:other}. At degree two there are no requests,
so the right side of \eqref{eq:two} is unchanged.
\end{proof}

\begin{lemma}\label{l:privatecentre}
A private vertex can serve as a centre under the same hypotheses
on live degree and witnesses as in Lemma~\ref{l:centre}. All the
conclusions of that lemma and the bound \eqref{eq:skip} still hold.
\end{lemma}
\begin{proof}
The private singleton edges contain no other vertex and have no
successor. They are special and do not enter the count of ordinary
edges. Each is live before deletion of the centre and lacks precisely
that centre afterwards. Consequently the list of incidences lacking
only the centre still has size $d-1$, including all singleton
incidences. The witness is ordinary, and there are still $I+1$
possible ordinary edges to choose from. The surviving vertices lose
at most one live edge each as before. This verifies every step
of the inverse count. The skip bound counts predecessors in a
fixed cyclic order, and allowing a private predecessor does not
change their uniqueness.
\end{proof}

\subsection{The leaf budget}

In the proof of Theorem~\ref{t:six} put $P=V$ and
$\lambda=1/16$. Nonprivate vertices again have weights
$u=1/(b-1)$ per incidence, giving total $w=1+u\le6/5$.
Private vertices have weight $13/20$. If a private vertex has
$r\ge1$ nonsingleton incidences, divide this weight equally among
them with zero on every singleton. If $r=0$ put it on a singleton.
A vertex with $r=0$ is never blocked and never involved in a
transfer.

Every leaf on a nonsingleton edge supplies one. Pay $1/5$ to each
nonleaf on an edge containing leaves and the full half-weight to
each leaf when at least two are present. One leaf can pay for
five nonleaves. With $\ell\ge2$ leaves the cost is at most
\[
 \frac35\ell+\frac15(6-\ell)\le\ell .
\]
This settles all blocked leaves. The prices for nonprivate
nonleaves lead to
\begin{equation}\label{eq:sixcost}
 D=\frac3{10}+\frac u2,\qquad e=\frac1{20}+\frac u4 .
\end{equation}
Indeed two witnessing edges leave $1/10+u/2$, while three or more
suffice since $u\le1/5$.

\subsection{Nonprivate vertices}

Every incident edge of a nonprivate vertex is ordinary. Take
\[
 a_j=\begin{cases}
 u& j<b-3,\\
 u-2\lambda/(b-2)& j\ge b-3,
 \end{cases}
 \qquad
 e_0=e,\quad e_j=\lambda\quad(j\ge1).
\]
Here $u\ge1/8=2\lambda$, so $a_j\ge\lambda$.
Also $\lambda\le e\le u$. Use the reserves of
Lemma~\ref{l:variable}.

For two witnessing edges at $d\ge3$, the case $I=0$ receives
the full $2e$. At $I\ge1$, the retained supply and transfers
give at least
\[
 (u-\lambda)+2\lambda=u+\lambda\ge\frac1{10}+\frac u2.
\]
The last inequality follows from $u\ge1/8$. This verifies the
modified \eqref{eq:other}. For all other cases covered by that
inequality we need only nonnegative retained supply.

At $d=2$ we have $I=b-2\ge4$. If $m=0$ the retained amount is
$2\lambda$, sufficient for both skips. If $m=2$ the amount
$(b-2)(u-\lambda)$ is at least $4u/2=2u$, which exceeds
$1/10+u/2$. With $m=1$ the middle branch of the reserve is
$\lambda$, since $I-1\ge1$. After deducting $\lambda$ and the
required $D$, the balance is
\[
 (b-2)(u-\lambda)-\lambda-D
    =\frac7{10}-\frac3{2(b-1)}-\frac{b-1}{16}.
\]
The function is concave and is positive both at six and at nine.
Using a fixed reserve $e$ in this case would take $e$ from every
missing incidence even when the charging sources had a large
supply. The reduction to $\lambda$ is what makes this estimate work.

At $d\ge3$ with one witness the remaining condition is
\begin{equation}\label{eq:sixone}
 I(u-R)+a_I+\lambda\frac{b-I-1}{I+1}\ge D.
\end{equation}
If $I=b-3$, then $I\ge3$ and $R=\lambda$. The first term alone
suffices since
\[
 (b-3)(u-\lambda)-D
    =\frac7{10}-\frac5{2(b-1)}-\frac{b-3}{16}\ge0 .
\]
This concave function has value $1/80$ at each endpoint.

Suppose $I<b-3$. When $I=1$, $R=e$ and the difference of the two
sides of \eqref{eq:sixone} is
\[
 \frac5{4(b-1)}+\frac{b-1}{32}-\frac1{32}-\frac7{20}.
\]
It is positive because $2\sqrt{5/128}>1/32+7/20$.
For $I=0$ or $I\ge2$ the left side has the common expression
\[
 (u-\lambda)(I+1)+\frac{b\lambda}{I+1}.
\]
The arithmetic-geometric mean bound is sufficient precisely when
\[
 25b(17-b)(b-1)\ge16(3b+2)^2 .
\]
The difference has second derivative $612-150b<0$ on $[6,9]$,
and is $1850$ at six and $944$ at nine. This proves
\eqref{eq:sixone} and finishes the nonprivate balances.

\subsection{Private vertices}

At a private nonleaf with $r\ge1$ ordinary edges the incidence
weight on them is $u_*=13/(20r)$. Every special incidence is a
singleton and is live. Since there is a singleton we have $r\le8$.
The only possible residual is $D_*=13/40-1/5=1/8$ for one
witness. Take $e=0$. If $r=1$, use $a_0=1/8$ and the same
amount for the reserve at $m=0$ when that ordinary edge is missing.
There are at least five singletons, so every account has $d\ge5$.
A sole witness is paid by the leaf deletion. No skip occurs.

For $2\le r\le8$ choose every $a_j=\lambda$ and take the private
vertex as an eligible centre by Lemma~\ref{l:privatecentre}.
All reserves are $\lambda\le u_*$. At $d\ge3$ with one witness
the amount
\[
 I(u_*-\lambda)+\lambda+
       \frac{\lambda(r-I-1)}{I+1}
    = I(u_*-\lambda)+\frac{r\lambda}{I+1}
\]
must be at least $1/8$. For $I=0$ this follows from $r\ge2$.
For $I\ge1$, $I+1\le r$, so the amount is at least $u_*$.
This suffices for $r\le5$. For $6\le r\le8$ use instead
\[
 2\sqrt{(u_*-\lambda)r\lambda}-(u_*-\lambda).
\]
Here $r(u_*-\lambda)=13/20-r/16\ge3/20$, and
$u_*-\lambda\le13/120-1/16=11/240$.
The displayed bound is at least $2\sqrt{3/320}-11/240>1/8$.

At $d=2$, a live singleton leaves room for at most one ordinary
edge. Thus $I\ge r-1$, while $d=2$ also forces $r\ge b-2\ge4$.
A skipped charge and an ordinary witness cannot occur together.
It suffices to have
\[
 (r-1)\left(\frac{13}{20r}-\frac1{16}\right)\ge\frac18 .
\]
The function on the left is concave. It has value $3/10$ at four
and $21/160$ at eight. These inequalities prove the required
balances for all private vertices.

\begin{proof}[Proof of Theorem~\ref{t:six}]
Apply Proposition~\ref{p:transfer} with the changes justified in
Lemmas~\ref{l:variable} and \ref{l:privatecentre}. The leaf and
nonleaf estimates prove the aggregate supply inequality. The
conclusion follows from Proposition~\ref{p:account}, including
strictness if some vertex is nonprivate. If every generator has
a private point, uniqueness of representations gives the strict
conclusion for intersecting generators as in Corollary~\ref{c:strict}.
\end{proof}

\section{Consequences for the number of generators and for graphs}
\label{s:applications}

\subsection{A density bound in the generator cube}

Let $v=|V|$ as above. For each point $x$, a state in which
$E_x$ is live is a subset of $V$ containing a prescribed set of
$k_x$ vertices. There are at most $2^{v-k_x}$ such subsets, and
many of these need not be states. Thus the elementary estimate
\begin{equation}\label{eq:cubebound}
 p_x\ge1-\frac{2^{v-k_x}}{M}
\end{equation}
can be useful for the largest degrees. Combined with bounds
for small degrees this yields conclusions without a maximum degree
assumption.

\begin{corollary}\label{c:density}
The generated family has an abundant point in each of the following
situations.
\begin{enumerate}[label=(\roman*)]
\item $M\ge 2^{v-2}$, with arbitrary generators.
\item $M\ge 2^{v-3}$, and the reduced generators of size at least
three satisfy \eqref{eq:overlap} for all the indicated pairs.
\item $M\ge 2^{v-4}$ and the generators are linear.
\item $M\ge 2^{v-5}$ and the generators are linear of sizes from
five to fourteen.
\item $M\ge 2^{v-6}$ and the generators are linear of sizes from
six to nine.
\end{enumerate}
\end{corollary}
\begin{proof}
For the bound $M\ge2^{v-j}$, any point of degree at least $j+1$
is abundant by \eqref{eq:cubebound}. If there is no such point
use the degree-$j$ result. In order these are the consequence of
Proposition~\ref{p:graph}, Theorem~\ref{t:three},
Theorem~\ref{t:main}, Theorem~\ref{t:five} and
Theorem~\ref{t:six}.
\end{proof}

Part (i) simply combines Knill's theorem with the cube count.
One may reduce $v$ to the number of nonempty irreducible generators
for the first, third, fourth and fifth parts without checking new
intersections or sizes. For the second part the identification of
point columns must be checked after a change of generators. Equal
incidence columns are, equivalently, points agreeing in every row,
so deleting a redundant generator does not split or merge such classes.

If the original convention excludes the empty union, let $M_0$
be its number of rows. The inequalities can then be tested with
$M=M_0+1$. An abundance conclusion for this larger family gives
at least $(M_0+1)/2$ occurrences in the original rows. In
particular it is a strict majority there.

\subsection{A correction from forbidden patterns}

The count \eqref{eq:cubebound} treats every superset of the edge as
a possible state. One can subtract forbidden choices on disjoint
groups of coordinates. For a vertex $i$ put
\[
 \Gamma_i=\bigcup_{x\in B_i}E_x,\qquad
 A_i=\{U\subseteq V:i\in U,\ E_x\not\subseteq U
                         \text{ for every }x\in B_i\}.
\]
A set in $A_i$ cannot be a state. In the uniform cube, for a
nonprivate $i$ in a linear system, the probability of $A_i$ is
\begin{equation}\label{eq:isolated}
 \alpha_i=\frac12\prod_{x\in B_i}(1-2^{1-k_x}).
\end{equation}
This follows by conditioning on $i\in U$ and using disjointness of
$E_x\setminus\{i\}$ for different $x\in B_i$. For private vertices
the formula gives zero, as required.

\begin{proposition}\label{p:packing}
Suppose the generators are linear. Fix a point $y$ and take any
$T\subseteq V$ such that the sets $\Gamma_i$, $i\in T$, are pairwise
disjoint and all avoid $E_y$. Then
\[
 p_y\ge1-\frac{2^{v-k_y}}{M}\prod_{i\in T}(1-\alpha_i).
\]
In particular $y$ is abundant if
$M\ge2^{v+1-k_y}\prod_{i\in T}(1-\alpha_i)$.
\end{proposition}
\begin{proof}
Count in the full cube conditioned on containing $E_y$.
All coordinates outside $E_y$ remain independent fair choices.
The events $A_i$ for $i\in T$ depend on disjoint sets of these
coordinates. The proportion of supersets of $E_y$ avoiding every
$A_i$ in this list is exactly the product in the statement.
The states with $E_y$ live lie among these supersets.
Now use \eqref{eq:absence}.
\end{proof}

There is a version where the supports $\Gamma_i$ can overlap but only
on the prescribed edge. Take $i\notin E_y$, and in the conditional
cube the probability of $A_i$ is
\[
 \alpha_i(y)=\frac12
  \prod_{x\in B_i}
  \bigl(1-2^{-|E_x\setminus(E_y\cup\{i\})|}\bigr).
\]
The same product estimate holds with these conditional probabilities
provided $\Gamma_i\setminus E_y$, $i\in T$, are disjoint.
Indeed, at each vertex the remaining unfixed sets after removing
$i$ are disjoint by linearity, and the different vertices use
disjoint unfixed coordinates by the new assumption. This may be
useful when the largest edge meets many of the available local
neighbourhoods.

\subsection{Maximal stable sets}

For a finite bipartite graph $G$ with parts $V$ and $X$ and no
isolated vertices, let $B_i\subseteq X$ be the neighbourhood of
$i\in V$. A stable set is a set containing no adjacent pair. It
is maximal if no vertex can be added to it while maintaining
stability. Maximality is by inclusion. Write $\mathcal M(G)$ for
the family of maximal stable sets.

\begin{lemma}\label{l:mis}
The map
\[
 U\longmapsto (V\setminus U)\cup L(U)
\]
is a bijection from the states of this incidence system onto
$\mathcal M(G)$. The fraction of maximal stable sets containing
$x\in X$ is $1-p_x$.
\end{lemma}
\begin{proof}
Every neighbour of a point of $L(U)$ is in $U$, giving stability.
Every vertex in $U$ has a live edge, hence a neighbour in $L(U)$.
Every point outside $L(U)$ has a neighbour in $V\setminus U$.
These two assertions prove maximality. Conversely for a maximal
stable set $A$ put $U=V\setminus A$. Here the difference removes
the vertices of $A$ on the $V$ side. The points of $X$ with all
neighbours in $U$ are exactly $A\cap X$, by maximality and stability.
Also each vertex of $U$ has a neighbour in $A\cap X$. Therefore
$U$ is a state and recovers $A$. The frequency statement follows
from \eqref{eq:absence}.
\end{proof}

\begin{corollary}\label{c:bipartite}
Let $G$ be as above with no four-cycle. Some vertex of $X$ belongs
to at most half the maximal stable sets in each of the following
cases.
\begin{enumerate}[label=(\roman*)]
\item Degrees on $X$ are at most four.
\item Degrees on $X$ are at most five and degrees on $V$ are
between five and fourteen inclusive.
\item Degrees on $X$ are at most six and degrees on $V$ are
between six and nine inclusive.
\end{enumerate}
In particular if the entire graph has maximum degree at most four,
each part has such a vertex. The same conclusion holds for regular
graphs of degree five or six with no four-cycle.
\end{corollary}
\begin{proof}
Two distinct neighbourhoods on the $V$ side have at most one
common point by the four-cycle condition. Apply the corresponding
generator theorem and Lemma~\ref{l:mis}. In the last cases the
same hypotheses are available after exchanging the two parts.
\end{proof}

Unrestricted subcubic bipartite graphs are covered by
\cite{BCST}, which allows four-cycles in that case. The second and
third parts of Corollary~\ref{c:bipartite} address degree ranges
outside the subcubic hypothesis. The two applications, when
available, initially select two vertices with no prescribed
relationship. A connectedness argument, in the spirit of the
graph formulation of \cite{BCST}, gives an edge.

\subsection{An adjacent pair and a strict endpoint}

For this paragraph write $\rho(v)$ for the fraction of maximal
stable sets containing $v$. Say that $v$ is rare if $\rho(v)\le1/2$
and strictly rare if $\rho(v)<1/2$. Adjacent vertices satisfy
\[
 \rho(v)+\rho(w)\le1
\]
because the two occurrence events are disjoint.

\begin{lemma}\label{l:edge}
Let a finite connected bipartite graph with at least one edge have
a rare vertex in each part. Then there are adjacent rare vertices.
If the graph is not complete bipartite then one can choose this
pair with at least one strictly rare endpoint.
\end{lemma}
\begin{proof}
Suppose there is a strictly rare vertex $v$, and suppose that no
edge joins a strictly rare vertex to a rare vertex. Every neighbour
of $v$ has frequency greater than $1/2$. Every neighbour of one
of those vertices is strictly rare by the edge inequality. Iterating
along paths, every vertex in the part opposite $v$ has frequency
greater than $1/2$, a contradiction.

If there is no strictly rare vertex, every edge has both endpoint
frequencies at least $1/2$, so both are exactly $1/2$. In particular
there is a rare pair. Moreover every maximal stable set contains
exactly one endpoint of every edge. Connectedness then forces each
maximal stable set to be a full part of the bipartition. If two
vertices in opposite parts were nonadjacent they could be extended
together to a maximal stable set, which is impossible. Hence the
graph is complete bipartite.
\end{proof}

\begin{corollary}
In a bipartite graph without four-cycles, with at least one edge
and maximum degree at most four, each component with an edge
contains an adjacent pair of rare vertices. The same holds for
a regular bipartite graph of degree five or six without four-cycles.
In every component other than a star one can require at least one
strictly rare endpoint.
\end{corollary}
\begin{proof}
A maximal stable set of a disjoint union is the independent choice
of a maximal stable set in each component, so all vertex frequencies
agree with the corresponding frequencies in their own component.
Apply Corollary~\ref{c:bipartite} to each component with an edge and
then apply Lemma~\ref{l:edge}. A complete bipartite graph without a
four-cycle has a part of size one and is a star.
\end{proof}

One cannot demand that both endpoints be strictly rare in every
nonstar component. On a path with five vertices labelled in order
$1,2,3,4,5$ the maximal stable sets are
\[
 \{1,3,5\},\qquad\{1,4\},\qquad\{2,4\},\qquad\{2,5\}.
\]
Only vertex $3$ has frequency below half. It is adjacent to two
vertices of frequency exactly half.

\section{Equality and reductions on both sides}\label{s:equality}

\subsection{When a local configuration gives a strict result}

For a family containing the empty set, a union closure generated by
a partition of $X$ has every point in exactly half the rows. The
question of whether these are the only equality cases is closely
related to the general conjecture. For example Long
\cite{LongEquality} derives the strict assertion for separating
families conditional on the general conjecture. Here we prove the
equality statement directly within the linear classes, without
requiring that constructions used to change frequencies preserve
the degree bounds.

\begin{lemma}\label{l:strongtriple}
Under the hypotheses of Lemma~\ref{l:triple}, suppose the family
contains the empty set and has no member of size one or two.
Then the weighted inequality in that lemma is strict.
\end{lemma}
\begin{proof}
Fix a prescribed triple $e$ and consider $Y=e$ in the proof of
Lemma~\ref{l:triple}. All three of its points are unpaired
occurrences, since no pair is a row. Their total available weight
is four. The only proper subrow of $Y$ is the empty set. Any
assignment to $Y$ must therefore have $P=Y$. Since $P$ must be
contained in the triple used for that assignment, only $e$ can be
used. Its total possible assignment is at most
\[
 A_{z,e}+A_{a_i,e}+A_{b_i,e}=\frac83<4 .
\]
This gives strict slack at one row of the summation, while every
other row has nonnegative slack. The assertion follows.
\end{proof}

For members of size one and two it is convenient to work with the
canonical nonempty irreducible generators. An isolated generator
here means one disjoint from every other canonical generator.

\begin{lemma}\label{l:peel}
Suppose the canonical generators are linear and all point frequencies
are at most $1/2$.
\begin{enumerate}[label=(\roman*)]
\item Every singleton generator is isolated.
\item If there are no singleton generators, every two-element
generator is isolated.
\end{enumerate}
\end{lemma}
\begin{proof}
Given a singleton $\{x\}$, the injection of Lemma~\ref{l:small}
must be onto. Thus removing $x$ from any row containing it gives
a row. A different generator $B$ containing $x$ would be the union
of $\{x\}$ and $B\setminus\{x\}$, contradicting irreducibility.

Now take a pair $\{x,y\}$. In the notation of Lemma~\ref{l:small}
we must have $N_2=N_0$ since the sum of the frequencies is at most
one. Thus every row containing the pair can have the pair removed
to give another row. If a different generator $B$ meets the pair,
it meets it in exactly one point by linearity. Apply the removal
to $B\cup\{x,y\}$ to obtain the nonempty row
$B\setminus\{x,y\}$. Some generator $C$ is contained in this row.
It is a proper subset of $B$ and has size at least two because
singletons have been excluded. This contradicts linearity.
\end{proof}

\begin{theorem}\label{t:strictfull}
Under the hypotheses of any of Theorems~\ref{t:main},
\ref{t:five} and \ref{t:six}, the maximum point frequency equals
$1/2$ if and only if the family consists of all unions of blocks
of a partition of $X$. In every other case a point occurs in
strictly more than half the rows.
\end{theorem}
\begin{proof}
The partition assertion in one direction follows by toggling a
single block. For the other, first keep only the canonical generators.
They form a subsystem of the given generators and preserve the
applicable bounds. The results for degrees five and six follow at
once from Corollary~\ref{c:strict} and Theorem~\ref{t:six}.

In degree four suppose every frequency is at most $1/2$. An isolated
generator contributes a direct factor with two choices, use or omit
that generator. Removing it and its points leaves all other point
frequencies unchanged. The remaining generators are still
irreducible, since a representation using fewer generators would
also have worked before removal. Use Lemma~\ref{l:peel} to remove
the singleton generators and then the pair generators. If any
generators remain, their family has no row of size one or two.
It cannot have three generators of size three through one point,
by Lemma~\ref{l:strongtriple}. Corollary~\ref{c:strict} shows that
the remaining generators must be disjoint. The removed generators
were isolated at the time of removal. All canonical generators are
therefore disjoint and form the asserted partition.
\end{proof}

The use of canonical generators cannot simply be dropped from this
last description. The three generators $\{x\}$, $\{y\}$ and
$\{x,y\}$ are linear and intersect, but produce the power set on
two points. Their canonical generators are disjoint, as required.

\subsection{Deleting redundant point columns}

There is an operation dual to keeping only the irreducible generators.
Suppose an edge $E_x$ can be expressed as a union of other edges,
\begin{equation}\label{eq:dualred}
 E_x=\bigcup_{y\in T} E_y,\qquad x\notin T.
\end{equation}
In a family row $F$, the indicator of membership of $x$ is then the
logical disjunction of the indicators for $y\in T$. Indeed the set
of selected generators meets $E_x$ precisely when it meets at least
one of the listed $E_y$. This holds for any representation of the
row. Therefore forgetting the point $x$ is injective on the family
and preserves all other frequencies.

\begin{proposition}\label{p:dualred}
Choose $X_0\subseteq X$ such that each $E_x$ is a union of edges
$E_y$ with $y\in X_0$. Define $B_i^0=B_i\cap X_0$. The projection
$F\mapsto F\cap X_0$ is a bijection onto the family generated by
the $B_i^0$. All retained frequencies are unchanged. In particular,
any sufficient condition in this paper can be applied to the
projected family to infer abundance in the original one.
\end{proposition}
\begin{proof}
Projection commutes with unions, giving surjectivity. Formula
\eqref{eq:dualred} and its indicator interpretation reconstruct all
omitted points. Alternatively the two state spaces on $V$ are
identical since the two edge lists generate the same unions.
Every original vertex belongs to a retained edge, since it belonged
to some original edge and that edge is covered by the retained list.
Thus each $B_i^0$ is nonempty.
\end{proof}

The smallest such list, up to choosing among equal columns, consists
of the distinct irreducible nonempty members of $\mathcal U$. This
follows by the induction on size used for the canonical generators
of $\mathcal F$. In particular the original incidence system may
have both large intersections and arbitrarily large point degrees,
provided the large edges are unions of retained ones. The degrees of
the retained points do not increase. The generator sizes, however,
can decrease, which is important for the interval results.

\begin{corollary}\label{c:dualstrict}
Suppose the reduced system of Proposition~\ref{p:dualred} satisfies
one of the three linear theorems in Theorem~\ref{t:strictfull}.
The original family has a strict majority point unless it too consists
of all unions of a partition.
\end{corollary}
\begin{proof}
If the reduced family has a strict majority point, it remains one.
Otherwise the reduced family is generated by disjoint blocks, and
the block indicators under the uniform law are independent fair
bits. Each omitted point is the disjunction of a nonempty set of
block indicators. If at least two different blocks occur in such
a disjunction, that point has frequency at least $3/4$. Otherwise
each omitted point simply joins a single block, giving a partition
description of the original family.
\end{proof}

As an example, start with any linear degree-four system on $X_0$.
For each nonempty $T$ from a prescribed collection of subsets of
$X_0$ add a point belonging to exactly the generators meeting $T$.
Each new edge is a union of retained ones, so the corollary applies.
Taking the whole ground set for $T$ gives a point in every generator,
and taking several large sets can produce arbitrarily many common
points between pairs of generators. The reduction describes precisely
why these particular nonlinearities preserve the relevant counting
measure.

\section{Examples outside extension criteria}\label{s:examples}

\subsection{A connected family with uniform degrees}

We exhibit systems with no private points and many generators whose
generated families have a strict majority point, even though the
systems are not Frankl-complete. The example will also explain a
limitation of using point weights intended to work in every extension.

Fix integers $d,b\ge2$ and a prime $p>\max(d,b)$. Let
\[
 X=\{0,\ldots,b-1\}\times\mathbb F_p .
\]
For $s\in\{0,\ldots,d-1\}$ and $a\in\mathbb F_p$ define the
generator
\[
 B_{s,a}=\{(t,a+st):0\le t<b\}.
\]
For each fixed $s$ these generators partition $X$. Hence every
point has degree $d$, every generator has size $b$, and the number
of generators is $dp$. Distinct parallel generators are disjoint
and two different slopes have at most one common point by uniqueness
of the solution of a linear equation over the field. Thus the
system is linear.

The incidence graph is connected. Using a slope zero generator
connects every point to one in column $t=0$. A slope one generator
connects $(0,a)$ to $(1,a+1)$, and slope zero then connects it to
$(0,a+1)$. These steps reach all field values since $p$ is prime.
Each generator contains a point, which proves the graph assertion.

When $d=4$ and $b\ge3$, Theorem~\ref{t:strictfull} gives a strict
majority point. Indeed no generator can be redundant since any other
one has the same size and a strictly smaller intersection with it.
The same applies to $d=5$ for $5\le b\le14$, and to $d=6$ for
$6\le b\le9$. These examples have no singleton edges in the dual,
so the strict improvement in \eqref{eq:master} already applies in
the accounting cases.

\subsection{An explicit obstruction to Frankl-completeness}

We give the direction of the regular threshold from
\cite[Theorem 1]{LongLinear} needed for the example. The construction
uses the whole petals in the necessity test there. We include the
extension itself to make clear what changes when rows outside the
generated family are allowed.

\begin{proposition}\label{p:notfc}
If a linear $b$-uniform system on $X$ has constant point degree $d$
and
\begin{equation}\label{eq:notfc}
 d(b-1)<2^{b-1}-1 ,
\end{equation}
then it is not Frankl-complete.
\end{proposition}
\begin{proof}
For each $x\in X$ take the $d$ pairwise disjoint sets
$B_i\setminus\{x\}$ from the generators through $x$. Call them
the petals at $x$. Let $\mathcal A_x$ contain every subset of $X$
omitting $x$, and all subsets containing $x$ that contain some full
petal at $x$. This family contains all generators and is union-closed.
Indeed a union containing $x$ keeps a petal from a row contributing
$x$.

For a family $\mathcal A$ define its balance at $z$ by
\[
 \beta_z(\mathcal A)=2|\{A\in\mathcal A:z\in A\}|-|\mathcal A|.
\]
The full cube has zero balances. In forming $\mathcal A_x$ we remove
exactly the rows containing $x$ with a proper subset on every petal.
Their number
\[
 H=(2^{b-1}-1)^d\,2^{|X|-1-d(b-1)}
\]
does not depend on $x$. Hence $\beta_x(\mathcal A_x)=-H$.
For a point $z$ on a petal the proper subsets on that petal have
one more omission than occurrence of $z$, and
$\beta_z(\mathcal A_x)=H/(2^{b-1}-1)$. For a point outside the
petals and different from $x$ the balance is zero.

Each $z$ shares a generator with exactly $d(b-1)$ other points.
Consequently
\[
 \sum_{x\in X}\beta_z(\mathcal A_x)=
 H\left(-1+\frac{d(b-1)}{2^{b-1}-1}\right)<0
\]
for every $z\in X$. To turn these sums into the balances of a single
extension, take $q$ copies of the list of families $\mathcal A_x$,
indexed by a new set $T$ of $q|X|$ points. Write $\mathcal C_t$
for the family indexed by $t\in T$. Enlarge $q$ if necessary so
$|T|\ge2$. The extension consists of the rows in the three lines below.
\begin{align*}
 &F\quad(F\in\mathcal F),\\
 &A\cup(T\setminus\{t\})\quad(t\in T,\ A\in\mathcal C_t),\\
 &A\cup T\quad(A\subseteq X).
\end{align*}
The three collections are disjoint by their traces on $T$, and
the intermediate collections for different $t$ are disjoint.
They are closed under union together. A union between different
intermediate collections has all of $T$, and each intermediate
family already contains $\mathcal F$ on $X$.

The resulting balance of $z\in X$ is
$\beta_z(\mathcal F)+q\sum_x\beta_z(\mathcal A_x)$.
For sufficiently large $q$ these are all strictly negative. The
extension contains the original generators and has no abundant
point of $X$. This proves failure of Frankl-completeness.
\end{proof}

For $d=4$ and $b\ge6$, \eqref{eq:notfc} holds, starting with
$20<31$ at $b=6$ and persisting as $b$ increases. The connected
examples above therefore distinguish the two questions for
arbitrarily large $b$ and $p$. In the degree-five interval one
can take $b=6$, since $25<31$, and in the degree-six interval
one can also take $b=6$, since $30<31$. In particular even the
regular bipartite example of degree six gives such a distinction.

The newly introduced points of $T$ may themselves be abundant.
Nothing in Proposition~\ref{p:notfc} gives a counterexample to
Frankl's conjecture. The construction only forces the abundant
point in an extension, if present, to lie outside the old support.

\subsection{What mixed sizes change}

One way to make connected systems with large size variation is to
use several disjoint systems and identify one point in each of
two systems. Provided the chosen points originally have degrees
summing to at most four, the degree bound of Theorem~\ref{t:main}
is preserved. The generators within each system retain their
intersections and those from different systems meet at most at
the identified point. Taking degree-two systems of sizes three
and arbitrarily large sizes provides such examples without any
private points. One can take the preceding field construction
with $d=2$ separately at both sizes.

The identified point has degree four. A direct product count of
the two original families need not compute the desired frequency.
For instance, consider two disjoint systems on
$\{x_1,a\}$ and $\{x_2,b\}$, each consisting of the two singleton
generators on its own ground set. Before identification there are
sixteen unions, and after identification only eight. The three
possible nonempty choices among the two copies of the identified
singleton produce the same point. This small example isolates
the counting issue even though its abundance is elementary.
The state bijection counts the rows after identification with the
correct multiplicities.

\section{Limits of the estimates and further questions}\label{s:limits}

\subsection{A restriction of the constant transfer rule}

We finish with a calculation about the scope of the degree-five
proof. It distinguishes an obstruction to that proof from a
restriction inherent in the problem. Assume all vertices are
nonprivate of a common size $b$, with the weights and ordinary
leaf prices of Section~\ref{s:five}. Retain a constant centre
transfer bound $\lambda$, and require that a leaf deletion use
at most the weight $u=1/(b-1)$ on its receiving incidence.
For a source with $d\ge3$, $m=1$ and $I$ missing incidences,
the largest left side allowed by the particular inequalities
\eqref{eq:reserve} and \eqref{eq:single} is at most
\begin{equation}\label{eq:ceiling}
 I(u-\lambda)+u+\lambda\frac{b-I-1}{I+1}
 =(I+1)u+\lambda\left(\frac b{I+1}-(I+1)\right).
\end{equation}
Indeed the reserve is at least $\lambda$, and even allowing a
full-incidence leaf transfer does not increase the bound.
If $b=t^2$ and $I=t-1$ this becomes $t/(t^2-1)$, independently
of $\lambda$. The residual $D=1/4+1/[2(b-1)]$ exceeds this for
$t\ge4$, since $t^2+1>4t$. Thus the uniform inequalities requiring
a check for every formal value of $I$ cannot cover even square
sizes starting at sixteen with these prices.

The indicated pattern is possible in a linear system, even if one
does not insist on uniformity away from the vertex under inspection.
Take an edge through the vertex carrying a leaf, $b-I-1$ other
edges through it with no leaves, and $I$ missing edges. For a
concrete realization take all these edges of size two with distinct
other endpoints. Give each of the $b-I-1$ desired nonleaf neighbours
one further live edge to a fresh vertex. Take the union of the
desired live edges. At the central vertex the values are exactly
$d=b-I$ and $m=1$. To complete all vertex degrees to $b$ while
preserving this state, start with this finite forest, take two
disjoint copies, and join corresponding vertices of degree below
$b$ by a new edge. Repeat this operation on the resulting graph
until all vertices have degree $b$. Every step decreases each
positive deficiency by one and produces a simple graph. Keep the
state only in the first original copy. No new edge lies inside the
state. The graph then defines a linear system of constant generator
size $b$ and point degree two. This system is already covered by
Knill's theorem. The obstruction \eqref{eq:ceiling} concerns an
inequality that uses only the degree-five upper bound on edge size,
discarding the better actual prices available on short edges.

\subsection{Further directions}

A more selective use of the inverse choices in
Lemma~\ref{l:centre} may be useful. For a fixed receiving state one
can test a candidate witnessing edge by restoring it and checking
whether all restored vertices other than the centre are indeed
leaves. If any one gains a second incidence, that choice cannot
produce the required source. The proof uses only the number $I+1$
of candidate edges before this test. An estimate sensitive to the
other incidences of the missing vertices might therefore increase
the available transfer.

Another question is whether estimates from the large-size method
can be combined with this refinement for mixtures of sizes at degree
five. The lower bound from adjoining edges pools supply over many
live degrees. The deletion proof needs some of the same supplies
at particular degrees, so adding the two estimates directly would
count some supplies twice. Lemma~\ref{l:allocation} gives a way
to restrict the pooled estimate to genuine slack, as was done
for the small ordinary degrees in Section~\ref{s:pool}.

Finally, allowing repeated intersections changes both inverse
multiplicities and the structure of failed deletions. At degree
three the obstruction can be managed for certain overlap sizes
because a nonleaf witness can pay for at most one other vertex.
Theorem~\ref{t:thirdweighted} leaves systems with larger overlaps
untreated. Neither that theorem nor the linear results establish
the conjecture for all families of bounded generator degree, or
for all linear systems without a degree bound.

\section*{Disclosure}
This manuscript was developed with substantial AI assistance in mathematical research, literature search, drafting and proof review. No formal verification or numerical experiment is claimed.

\end{document}